\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=24mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,tabularx,array,tikz,mathtools,enumitem}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{float}
\usepackage{hyperref}
\definecolor{inkblue}{RGB}{26,69,101}
\definecolor{treered}{RGB}{145,61,38}
\definecolor{softteal}{RGB}{29,99,93}
\colorlet{blueink}{inkblue}
\colorlet{teal}{softteal}
\colorlet{rust}{treered}
\colorlet{paper}{white}
\hypersetup{colorlinks=true,linkcolor=inkblue,citecolor=softteal,urlcolor=inkblue,
 pdfauthor={Eren Ercan},bookmarksnumbered=true,bookmarksdepth=2}
\allowdisplaybreaks[2]
\newcommand{\prf}[2]{\hyperref[#1]{#2}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\R}{\mathbb R}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\xx}{\boldsymbol{x}}
\newcommand{\ev}{\mathcal G}
\newcommand{\poly}{\mathcal P}

\newcommand{\spn}{\operatorname{span}}
\newcommand{\C}{\mathbb C}

\newcommand{\HH}{\operatorname{Hess}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Q}{\mathbb Q}
\hypersetup{pdftitle={Sharp recovery from cubic moments with a linear number of replacements}}
\title{Sharp recovery from cubic moments\\with a linear number of replacements}
\author{Eren Ercan}\date{}
\begin{document}
\maketitle
\begin{abstract}
For an absolute \(c>0\) and large \(d\), let \(1\le J\le cd\) rows of a generic \(n\)-point sample in \(\R^d\) be replaced arbitrarily. Below \(6(n+J)=d^2+6d+11\), every representation in \(n\) rows of the reported moments through degree three retains at least \(n-4J\) original rows. The loss is sharp for \(n\ge4J\). For every \(J\ge1\), disjoint generic samples can give the same report at and above equality. For a generic sum of \(m\) cubes on \(\C^D\), allowing \(1\le e\le cD\) extra cubes loses at most \(2e\) original terms when \(6(m+e)<(D+1)(D+2)\), and all can disappear at and above equality for every \(e\ge1\). Below these counts we construct disjoint representations for \(J/d\to 1-1/\sqrt3\) and \(e/D\to2-2/\sqrt3\), respectively. For quadratically many original terms these constants are sharp when the nonzero displacements of all matched terms span a space of dimension \(o(D)\). We use separated quantum expanders to control simultaneous Hessians. For \(d=o(n)\) and independent observations with densities and finite covariance, the minimax squared error for mean estimation at failure probability \(e^{-\ell d}\) jumps from order \(d/n\) to order \(n/d\) at the first failing size, in covariance units.
\end{abstract}
\section{How many observations must survive?}\label{sec:intro}
A sample consists of \(n\) points \(x_i\in\R^d\). After seeing it an adversary replaces up to \(J\) points by arbitrary ones. Of the resulting list \(\xx\) we retain only
\[
 S(\xx)=\left(\sum_i x_i^\alpha\right)_{1\le|\alpha|\le3},
 \qquad N_d=\binom{d+3}3-1,\qquad a_d=\frac{N_d}d=\frac{d^2+6d+11}6 .
\]
A list is generic if its scalar entries are algebraically independent over \(\Q\), as holds almost surely under any joint density. Two generic lists need only be generic individually.

\begin{thm}\label{th:edit}
There is an absolute \(c_*>0\) such that for all sufficiently large \(d\) and \(J\ge1\) the following hold.
\begin{enumerate}[nosep,label=\textup{(\roman*)}]
\item If \(J\le c_* d\) and \(n+J<a_d\), two generic lists giving the same \(S\) after at most \(J\) edits each have at least \(n-4J\) original points in common. The minimum is \(\max(0,n-4J)\), except that for \(n=3,J=1\) it is one. For \(n\ge4J\) all extremal changes come from pairs of squares under joint affine maps. The minimum against \emph{any} representation of the edited moments in \(n\) rows is \(\max(0,n-4J)\) for \(n\ge4\), and \(\max(0,n-J)\) otherwise.
\item If \(n+J\ge a_d\), there are disjoint generic lists giving the same \(S\) after at most \(J\) edits each. The two lists can be coupled with both marginal laws absolutely continuous.
\end{enumerate}
\end{thm}

\clearpage\noindent\begin{minipage}{\linewidth}
\begingroup
\setcounter{tocdepth}{1}
\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.1em}}
\makeatother
\pdfbookmark[1]{Contents}{front-contents}\tableofcontents
\endgroup
\end{minipage}\par\smallskip

\begin{table}[H]
\pdfbookmark[1]{Table of results}{front-results}
\centering\small
\caption{Table of results. The last column links to the proofs.}\label{tab:results}
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.285\linewidth} >{\raggedright\arraybackslash}X >{\raggedleft\arraybackslash}p{.108\linewidth}@{}}
\toprule
Input or hypotheses & Conclusion & Proof\\
\midrule
\(n+J<a_d,\ J\le c_*d\) & Sharp loss of \(4J\) rows for \(n\ge4J\) &\prf{pf:upper}{\ref*{th:edit}(i)}\\
\(n+J\ge a_d,\ J\ge1\) & Disjoint generic lists for every allowance &\prf{pf:lower}{\ref*{th:edit}(ii)}, \prf{pf:alledits}{\ref*{co:alledits}}\\
Homogeneous cubes & Sharp loss of \(2e\) terms below the count for \(e\le cD\). Disjoint from equality for every \(e\ge1\) &\prf{pf:waring}{\ref*{th:waring}}, \prf{pf:waring-converse}{\ref*{th:waring-converse}}\\
\(t\) prescribed lines to omit & Shortest length \(m+\min\{\lceil t/2\rceil,R-m\}\) for a linear allowance &\prf{pf:profile}{\ref*{co:profile}}\\
\(J/d\to1-1/\sqrt3\) or \(e/D\to2-2/\sqrt3\) & Total loss below the counts, with matching leading constants for \(o(D)\) directions & \prf{pf:scale}{\ref*{th:scale}}, \prf{pf:manydirections}{\ref*{th:manydirections}}\\
Nonzero prescribed weights & Discrepancies on at most \(2e\) independent lifts &\prf{pf:weights}{\ref*{th:weights}}\\
\(J\le c_*d,\ d=o(n)\) & Mean estimation and the jump in minimax error &\prf{pf:stat}{\ref*{th:stat}}, \prf{pf:transition}{\ref*{co:transition}}\\
Two disjoint projections & Dimension gain from separated quantum expanders & \prf{pf:quantum}{\ref*{le:quantum}}\\
Cubic gradients & Maximal rank and simultaneous Hessian estimates & \prf{pf:interp}{\ref*{th:interp}}, \prf{pf:local}{\ref*{th:local}}\\
Positive weights, \(d\ge2\) & Sharp real threshold and birational recovery below it &\prf{pf:main}{\ref*{th:main}}, \prf{pf:weighted}{\ref*{th:weighted}}\\
A general cubic & Full symmetric monodromy and general position of its critical points &\prf{pf:mon}{\ref*{le:mon}}, \prf{pf:contact}{\ref*{th:contact}}\\

\bottomrule
\end{tabularx}
\end{table}

\clearpage
\paragraph{Why one replacement counts twice in the comparison.}
Keep the \(n-J\) untouched rows \(A\) on the first side and call the insertions \(U\). Against another compatible list with untouched rows \(B\) and insertions \(V\) we have
\[
 S(A)=S(B)+S(V)-S(U).
\]
Thus the right side moves \(n+J\) points. To see why even one edit can lose four original rows, rotate the four vertices of a square about its centre. The first three sums stay fixed by central symmetry and equality of the second sums. Any three vertices are an affine basis of the plane, so one can place them at three generic observations and insert the fourth in place of an unrelated row.

\begin{figure}[H]\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\foreach \x/\angle/\head in {3.55/0/{One insertion},11.35/53.130102/{A second possible original}}{
 \begin{scope}[shift={(\x,3.22)}]
 \node[font=\bfseries] at (0,3.03){\head};
 \draw[black!18] (-2.9,0)--(2.9,0) (0,-2.52)--(0,2.52);
 \draw[black!32,densely dotted] (0,0) circle (2.15);
 \foreach \t in {45,135,225,315}{
 \draw[black!24] (\t:2.15)--({\t+90}:2.15);
 }
 \begin{scope}[rotate=\angle]
 \draw[softteal,dashed,thick] (45:2.15)--(225:2.15) (135:2.15)--(315:2.15);
 \draw[inkblue,very thick] (45:2.15)--(135:2.15)--(225:2.15)--(315:2.15)--cycle;
 \foreach \a in {135,225,315}{\fill[inkblue] (\a:2.15) circle(3.25pt);}
 \draw[treered,line width=1.15pt,fill=white] (45:2.15) circle (4.1pt);
 \end{scope}
 \fill[softteal] (0,0) circle (2.3pt);
 \end{scope}
}
\draw[thick,->,softteal] (6.1,3.21)--(8.76,3.21) node[midway,above=4pt] {\(\cos\theta=3/5\)} node[midway,below=4pt] {\(\sin\theta=4/5\)};
\draw[treered,->] (6.51,5.04)--(5.31,4.80);
\node[treered,anchor=west] at (5.47,5.34){Inserted point};
\fill[inkblue] (1.04,.37) circle (3.25pt);
\node[anchor=west] at (1.25,.37){Untouched};
\draw[treered,thick,fill=white] (4.53,.37) circle(4.1pt);
\node[anchor=west] at (4.74,.37){Inserted};
\node[anchor=west] at (7.30,.37){\(\displaystyle\sum x_i=\sum x_i^3=0,\quad\sum x_ix_i^\top=4 I_2\)};
\end{tikzpicture}
\caption{Four original rows can disappear after one replacement. The vertices on the left are \((\pm1,\pm1)\), and cubes denote symmetric powers. Apply the same affine map to both squares. Each original sample consists of the three filled vertices on its side and one freely chosen discarded point. Section~\ref{sec:match} proves that every equality case with \(n\ge4J\) decomposes into such pairs.}\label{fig:squares}
\end{figure}

\paragraph{How the linear range enters.}
Lifting \(x\) to \((1,x)\) converts the comparison to an identity of sums of cubes with prescribed coefficients. A tangent relation between the two sides differentiates to a bound for the span of simultaneous Hessian images. We first show that a fixed number of symmetric matrices on each row can expand a subspace whenever two disjoint sets of rows both retain most of its dimension. Pisier's separated quantum expanders give the matrices. The main interpolation step transfers the rank bound to Hessians of cubics with prescribed critical points. The simultaneous comparison occupies Sections~\ref{sec:mechanism}--\ref{sec:match}.

\paragraph{Homogeneous cubes.}
For a homogeneous cubic on \(\C^D\) the count is \((D+1)(D+2)/6\). Theorems~\ref{th:waring} and~\ref{th:waring-converse} give sharp persistence for \(e\le cD\) extra cubes below the count and disjointness for every \(e\ge1\) at and above it. At equality a finite Fourier sum gives a regular longer decomposition. Corollary~\ref{co:profile} gives the shortest alternative omitting any prescribed set of lines for ranks within \(cD\) of the generic rank \(R=\lceil(D+1)(D+2)/6\rceil\). Theorem~\ref{th:scale} shows why the allowances for edits and extra terms must be restricted even below their respective counts.

\clearpage\paragraph{Recovering weighted points.}

For prescribed nonzero weights \(w_i\) write
\[
 S_w(\xx)=(\sum_i w_i x_i^\alpha)_{1\le|\alpha|\le3}.
\]
Identify lists differing by a permutation of the pairs \((w_i,x_i)\). General means on a nonempty Zariski open subset over \(\C\). For real parameters this excludes a Lebesgue null set.

\begin{thm}\label{th:main}
Let \(d\ge2\) and fix positive weights. The following statements hold for almost every real list of points.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item If \(n<a_d\), the list is uniquely determined by \(S_w\), even among complex lists with the given weights.
\item If \(n=a_d\), the number of real representations is finite, positive and even.
\item If \(n>a_d\), the real fibre is locally smooth of dimension \(nd-N_d\) and contains a curve moving every point with nonzero velocity.
\end{enumerate}
\end{thm}

For example, in dimension five the \(55\) observed numbers determine ten general points. Eleven points already give more than one answer over the reals. Equality occurs for \(d\equiv1,5\pmod6\). In dimension one the three power sums of three equally weighted points determine their elementary symmetric functions by Newton's identities.

\begin{thm}\label{th:weighted}
For \(n<a_d\) fix \(w\in(\C^\times)^n\). Fix also any \(v\in(\C^\times)^l\), \(l\le n\). For general \(\xx\), if \(S_v(\boldsymbol y)=S_w(\xx)\), the two lists of weighted points coincide up to permutation. The conclusion holds almost everywhere simultaneously for countably many prescribed competitors. For the given weights the map from lists modulo weight-preserving permutations to the moment image is birational.
\end{thm}
The theorem does not require equal total weights. In particular, with unit weights the power sums of degrees one through three generate the field of multisymmetric rational functions whenever \(nd<N_d\). Under any joint density this gives recovery of the unordered sample almost surely. Every symmetric Borel decision can therefore be made from these moments with unchanged risk. Here the moments are available with unlimited precision.

\paragraph{Why critical points occur.}
Let \(\poly_d\) be the space of polynomials of degree at most three with zero constant term. If \(P(X)=\sum_\alpha c_\alpha X^\alpha\), then
\begin{equation}\label{eq:dual}
 c^\top \mathrm d S_w(\xx)[h]=\sum_i w_i\nabla P(x_i)^\top h_i .
\end{equation}
Thus a normal vector to the moment image is a cubic critical at the sample. If a second list also represents a general point of this image, differentiation forces it to have the same normal space. We will show that a general cubic in this space, as the sample varies, is general among \emph{all} cubics.

\begin{figure}[H]
\centering
\begin{tikzpicture}[>=Stealth,font=\small]
\node at (7.55,5.95) {\(\displaystyle P_t(x,y)=\frac{x^3+y^3}{3}-t x-y+\frac{x(y-1)}2\)};
\begin{scope}[shift={(3.6,2.55)},x=2.1cm,y=1.64cm]
\draw[->,black!55] (-1.6,0)--(1.61,0) node[right,black] {\(x\)};
\draw[->,black!55] (0,-1.42)--(0,1.77) node[above,black] {\(t\)};
\foreach \y in {-.5,.55} \draw[densely dashed,black!55] (-1.52,\y)--(1.53,\y);
\draw[thick,inkblue,domain=-1.16:1.32,samples=95] plot (\x,{\x*\x+.5*(sqrt(1-.5*\x)-1)});
\draw[thick,treered,domain=-1.52:1.49,samples=95] plot (\x,{\x*\x-.5*(sqrt(1-.5*\x)+1)});
\node[inkblue] at (-.54,1.34) {\(y>0\)};
\node[treered] at (.61,-1.13) {\(y<0\)};
\foreach \u in {-.685976, .815616} \fill[inkblue] (\u,.55) circle(2.9pt);
\foreach \u in {-1.300903,1.171263} \draw[treered,very thick,fill=white] (\u,.55) circle(2.7pt);
\foreach \u in {-.766876,.641891} \draw[treered,very thick,fill=white] (\u,-.5) circle(2.7pt);
\node[anchor=west] at (1.57,.55) {\(4\)};
\node[anchor=west] at (1.57,-.5) {\(2\)};
\draw[inkblue,line width=.9pt] (.064,-.004) ellipse (.26 and .28);
\end{scope}
\draw[inkblue,densely dotted] (4.18,2.66)--(8.0,4.98);
\draw[inkblue,densely dotted] (4.17,2.43)--(8.0,.66);
\draw[inkblue!25] (8,.66) rectangle (15.16,4.98);
\node at (11.58,4.56) {\(\displaystyle t-t_*=\xi^2\)};
\foreach \u/\l in {9.73/{t-t_*},13.4/{\xi}}{
\draw[->,black!40] (\u-1.34,2.84)--(\u+1.39,2.84);
\draw[->,black!40] (\u,1.58)--(\u,4.06);
\node at (\u,1.08) {\(\l\)};}
\draw[very thick,inkblue,->] (10.65,2.84) arc(0:350:.92);
\fill[inkblue] (10.65,2.84) circle(2.5pt);
\draw[very thick,inkblue,->] (14.32,2.84) arc(0:170:.92);
\draw[very thick,softteal,->] (12.48,2.84) arc(180:350:.92);
\fill[inkblue] (14.32,2.84) circle(3pt);
\fill[softteal] (12.48,2.84) circle(3pt);
\draw[->] (11.23,3.35)--(11.92,3.35);
\node at (3.6,-.26) {\(t=x^2+\tfrac12(\pm\sqrt{1-x/2}-1)\)};
\node at (11.58,-.26) {One loop exchanges two critical points.};
\end{tikzpicture}
\caption{A single transposition. The real critical equations on the left have two distinct minima as functions of \(x\). Horizontal slices count the real solutions at \(t=0.55\) and \(-0.5\). Near the circled minimum the complex equation has the local coordinate \(\xi\) shown on the right. The other two roots stay simple. Lemma~\ref{le:mon} separates the corresponding branch values in every dimension.}\label{fig:fold}
\end{figure}

The two issues are independence and motion. Independent gradient conditions give the expected dimension. To let the cubic vary through an open set, its critical points must also move freely with the coefficients. The second requirement is where Hessians enter.

\begin{thm}\label{th:interp}
For general \(\xx\) the map
\[
 \ev_{\xx}\colon\poly_d\longrightarrow(\C^d)^n,\qquad P\longmapsto(\nabla P(x_i))_i
\]
has rank \(\min\{nd,N_d\}\). If \(nd<N_d\), a general member of its kernel has nonsingular Hessian at every \(x_i\).
\end{thm}

\paragraph{Related work.}
For reconstruction with repeated observations from selected sample
statistics see Yang, Provost and Ahmed \cite{YPA}. Here we keep all
moments through degree three after arbitrary edits. The higher-degree
problem \cite{higher} shares the Hessian expansion argument. The
cubic threshold requires a separate interpolation theorem. For homogeneous forms the Alexander--Hirschowitz theorem concerns double points. In an affine chart those impose a value and all first derivatives. Brambilla and Ottaviani \cite[Theorem 1.1]{partial} consider values with selected derivative conditions. Here the values are free. We adapt their argument for cubic double points \cite[\S5]{bo}, using blocks of six coordinates to preserve the rounding of \(a_d\). In the plane Arredondo and Muci\~no-Raymundo \cite[Theorem 1]{plane} study four critical points of a cubic. For mixtures with a common unknown covariance, Agostini, Am\'endola and Ranestad \cite[Theorems 22--23]{aar} classify dimensions at order three with variable mixing weights. We treat prescribed weights. The statistical problem concerns the moments of a random sample. For the full i.i.d.\ sample, Hopkins \cite[Theorem~1.2]{hopkins} gives a polynomial-time estimator at the finite-covariance rate. Our comparison concerns information and allows arbitrary Borel decisions.

\section{Restriction in codimension six}\label{sec:restriction}

We use two sequences. In the lower system write \(m_d=\lceil a_d\rceil-1\), and in the upper system write \(m_d=\lceil a_d\rceil\). Extend the formula to \(d=0\). Put \(\Delta u_d=u_d-u_{d-6}\). Direct subtraction gives
\begin{equation}\label{eq:difference}
 \Delta^0m_d=m_d,\qquad \Delta m_d=2d,\qquad \Delta^2m_d=12,\qquad
 \Delta^3m_d=0.
\end{equation}
The ranges of \(d\) for the four matrices below start at \(1,7,12,18\), respectively.

Choose \(f\) disjoint blocks of six coordinates in \(\C^d\), \(0\le f\le3\). Each block defines the coordinate subspace \(L_j\) on which those six coordinates vanish. Let \(\poly_{d,f}\subseteq\poly_d\) consist of polynomials vanishing identically on each \(L_j\). A basis consists of the monomials in \(\poly_d\) involving a variable from every chosen block. This description uses formal restriction and applies coefficient by coefficient.

Let \(A_f(d)\) be the matrix on this basis with the following derivative rows, taken at general points of the indicated spaces.
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lll@{}}
\toprule
Point location & Number & Derivatives per point\\
\midrule
Ambient space & \(\Delta^f m_d\) & All \(d\)\\
Each \(L_j\), if \(f>0\) & \(\Delta^{f-1}m_{d-6}\) & The six in block \(j\)\\
\bottomrule
\end{tabular}
\end{center}
Tangential derivatives at each \(L_j\) vanish on the entire space \(\poly_{d,f}\). The assertion for a matrix will always be full row rank in the lower system and full column rank in the upper system. It suffices to prove both for \(A_0(d)\). Deleting complete groups of rows preserves row independence, and adding rows preserves column independence.

\begin{lem}\label{le:reduce}
For \(f=0,1,2\), the assertions for \(A_f(d-6)\) and \(A_{f+1}(d)\) imply the assertion for \(A_f(d)\), whenever the two diagonal problems are defined.
\end{lem}
\begin{proof}
Take another block of six coordinates, with vanishing subspace \(H\). Restriction to \(H\) gives a split sequence
\begin{equation}\label{eq:split}
 0\longrightarrow\poly_{d,f+1}\longrightarrow\poly_{d,f}
 \longrightarrow\poly_{d-6,f}\longrightarrow0 .
\end{equation}
Indeed one extends a polynomial on \(H\) by ignoring the new coordinates. The remaining monomials involve the new block.

Specialize \(\Delta^f m_{d-6}\) of the ambient points to \(H\). For each old \(L_j\), put \(\Delta^{f-1}m_{d-12}\) of its points on \(L_j\cap H\). The \(d-6\) tangential derivatives at the new points of \(H\), together with the six old normal derivatives at each intersection point, give precisely \(A_f(d-6)\) on the restriction. All these rows vanish on \(\poly_{d,f+1}\).

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\node[font=\bfseries] at (3.2,5.42) {One old subspace and one new};
\node[font=\bfseries] at (11.15,5.42) {The \(434\) derivative rows};
\begin{scope}[shift={(.05,.04)}]
 \fill[inkblue!12] (.1,1.55)--(4.8,1.55)--(6.5,3.66)--(1.8,3.66)--cycle;
 \draw[inkblue,line width=.65pt] (.1,1.55)--(4.8,1.55)--(6.5,3.66)--(1.8,3.66)--cycle;
 \fill[softteal,opacity=.12] (2.28,.10)--(3.98,2.21)--(3.98,4.98)--(2.28,2.87)--cycle;
 \draw[softteal,line width=.65pt] (2.28,.10)--(3.98,2.21)--(3.98,4.98)--(2.28,2.87)--cycle;
 \draw[black,very thick] (2.28,1.55)--(3.98,3.66);
 \node[text=inkblue,anchor=south west] at (.22,1.53) {\(\boldsymbol{L}\)};
 \node[text=softteal] at (3.73,4.43) {\(\boldsymbol{H}\)};
 \foreach \i in {0,...,6} {
  \fill[inkblue] ({1.1+.177*\i},2.48) circle(1.8pt);
  \fill[inkblue] ({1.41+.177*\i},2.87) circle(1.8pt);
  \fill[softteal] ({2.5+.182*\i},{2.64+.226*\i}) rectangle ++(.081,.081);
  \fill[softteal] ({2.5+.182*\i},{2.31+.226*\i}) rectangle ++(.081,.081);
 }
 \foreach \u in {.19,.70} {
  \draw[fill=white,line width=.9pt] ({2.28+1.70*\u},{1.55+2.11*\u}) circle(3.1pt);
 }
 \foreach \i in {0,...,3} \foreach \j in {0,...,2} {
   \draw[treered,line width=.8pt] ({4.59+.32*\i},{4.21+.30*\j}) -- ++(.12,.12) ++(-.12,0)--++(.12,-.12);
 }
 \node[inkblue] at (.77,3.54) {\(14\) on \(L\)};
 \draw[inkblue,->] (1.08,3.34)--(1.39,2.97);
 \node[treered] at (5.22,3.94) {\(12\) free};
 \node[softteal,anchor=east] at (2.10,4.38) {\(14\) on \(H\)};
 \draw[softteal,->] (2.11,4.30)--(2.95,3.29);
 \node[anchor=west] at (3.82,1.04) {\(2\) on \(L\cap H\)};
 \draw[->] (3.97,1.29)--(3.05,1.58)--(2.66,1.89);
 \node[anchor=west] at (.0,.48) {\(d=13\)};
\end{scope}
\begin{scope}[shift={(7.24,0)}]
 \node[inkblue] at (4.02,4.91) {\(116\)};
 \node[softteal] at (6.4,4.91) {\(324\)};
 \fill[inkblue!12] (3.10,3.06) rectangle (4.92,4.58);
 \fill[softteal!12] (4.92,.36) rectangle (7.86,3.06);
 \draw[black!55] (3.10,.36) rectangle (7.86,4.58);
 \draw[black!55] (4.92,.36)--(4.92,4.58);
 \draw[black!55] (3.10,3.06)--(7.86,3.06);
 \node[inkblue] at (4.01,3.82) {\(\boldsymbol{A_1(7)}\)};
 \node at (6.40,3.82) {\Large \(0\)};
 \node[softteal] at (6.4,1.72) {\(\boldsymbol{A_2(13)}\)};
 \node[black!65] at (4.01,1.72) {\Large \(*\)};
 \foreach \v/\r in {4.16/14\cdot7,3.48/2\cdot6,2.56/14\cdot6,1.72/14\cdot6,.88/12\cdot13}
    \node[anchor=east] at (2.93,\v) {\(\r\)};
 \foreach \v in {4.16,2.56} {\fill[softteal] (1.04,\v) rectangle ++(.11,.11);}
 \draw[fill=white,line width=.9pt] (1.1,3.51) circle(3.1pt);
 \fill[inkblue] (1.1,1.75) circle(2.3pt);
 \draw[treered,line width=.85pt] (1.03,.83)--++(.15,.15)++(-.15,0)--++(.15,-.15);
 \draw[softteal,thick] (.90,4.21)--(.51,4.21)--(.51,2.61)--(.90,2.61);
 \node[rotate=90,softteal,font=\footnotesize] at (.17,3.40) {same points};
\end{scope}
\end{tikzpicture}
\caption{Restricting \(A_1(13)\) to \(H\) in the lower system. Each square on \(H\) gives seven tangential derivatives to the first block and six normal derivatives to the second. The two intersection points contribute only to the first block. The \(116+324\) columns split into those independent of the new block and those vanishing on \(H\).}\label{fig:restrict}
\end{figure}

On \(\poly_{d,f+1}\) the remaining rows give \(A_{f+1}(d)\). Indeed the ambient points left free number \(\Delta^{f+1}m_d\). On every old \(L_j\) the remaining points number \(\Delta^f m_{d-6}\), precisely the number of points on the new \(H\) that still contribute their six normal derivatives. At an intersection point each basis monomial in the kernel has at least two vanishing factors, so every first derivative there vanishes.

In the column order of Figure~\ref{fig:restrict}, this gives the block matrix
\[
 \begin{pmatrix}
 A_f(d-6)&0\\
 *&A_{f+1}(d)
 \end{pmatrix}.
\]
The two diagonal rank conditions hold simultaneously. Each is a nonempty Zariski open condition on the specialized point parameters, since projection onto the parameters used by each block is onto. Their intersection is nonempty by irreducibility. The displayed matrix has full row rank when both diagonal blocks do, and full column rank when both do. A nonzero minor at a specialization remains nonzero for general points.
\end{proof}

\section{The finite calculations}\label{sec:bases}
\begin{lem}\label{le:three}
The matrix \(A_3(d)\) is invertible for every \(d\ge18\).
\end{lem}
\begin{proof}
A monomial using all three blocks has one factor from each. Thus the unknown is a trilinear form on three six-dimensional spaces \(A,B,C\). On the subspace \(A=0\) we have twelve pairs \((b,c)\) at which \(T(\cdot,b,c)\) is prescribed, and likewise for the other blocks. The matrix has \(216\) rows and columns.

Split each space into two triples of coordinates. For each pair of triples in \(B,C\), take the three pairs \((e_i,e_i)\) of corresponding basis vectors. In each pair of triples in \(A,C\), take \((e_i,V_i)\), and in \(A,B\) take \((X_i,Y_i)\). The subscripts select the rows of the matrices
\[
 V=\begin{pmatrix}1&1&1\\1&0&1\\0&1&1\end{pmatrix},\quad
 X=\begin{pmatrix}1&0&1\\0&1&1\\1&1&0\end{pmatrix},\quad
 Y=\begin{pmatrix}1&0&1\\1&1&1\\1&1&0\end{pmatrix}.
\]
For each choice of three triples, the first two sets of homogeneous conditions give
\[
 T(e_a,e_b,\cdot)=\lambda_{ab}(e_b\times V_a).
\]
We identify a covector with its coordinate vector. The cross product is the vector of signed minors, which is nonzero since each \(V_a\) has at least two nonzero entries. The last conditions have coefficient matrix
\[
 \left(X_{ia}Y_{ib}(e_b\times V_a)_k\right)_{(i,k),(a,b)}.
\]
In lexicographic order its determinant is \(1\). To see elimination directly, write the unknowns in rows as \((a,b,c),(u,v,w),(s,t,z)\). The first three equations give \(c=z=0,\ s=-a\). The last three give \(b+v=a+u=a-b-v=0\), so \(a=u=s=0\). The middle three then give \(v=t=w=0\), hence \(b=0\). Thus each of the eight trilinear restrictions is zero.
\end{proof}

\begin{lem}\label{le:base}
Both rank assertions hold for \(A_0(d)\) at \(1\le d\le11\), for \(A_1(d)\) at \(12\le d\le17\), and for \(A_2(d)\) at \(12\le d\le17\). In the first two cases the lower kernel contains a polynomial with invertible Hessian at the first ambient point. For \(A_1\) its Hessian at the first point on \(L_1\) also has mixed block of rank six between normal and tangential coordinates.
\end{lem}
\begin{proof}
The companion script \texttt{linear\_checks.py} reproduces the finite tables below. Work modulo \(65537\). Use the first \(f\) consecutive blocks of six. Order monomials by degree and then lexicographically by their nondecreasing tuples of indices. Begin with the ambient points, then take the points on each \(L_j\) in order, always taking derivatives in increasing coordinate order. For each system start \(z=1\). Before each successive coordinate set
\[
 z\gets 16807z\bmod2147483647,\qquad x\gets z\bmod65537 .
\]
Generate all \(d\) coordinates before zeroing the required block at a point on \(L_j\). For \(A_0\) also set the first point to zero after generating it.

In each matrix scan the columns from left to right, retaining a column if it increases the rank. For a lower matrix with \(f=0,1\), put ones on the remaining coordinates of the coefficient vector and solve for its retained coordinates by elimination so that the product is zero. For a word \(I=(i_1,\ldots,i_r)\), the formulas for its column and its Hessian are
\[
 \partial_a X^I=\sum_{j:i_j=a}\prod_{k\ne j}X_{i_k},\qquad
 \partial_b\partial_a X^I=\sum_{\substack{j\ne l\\ i_j=a,\ i_l=b}}\prod_{k\ne j,l} X_{i_k}.
\]
Write \(r_-,r_+\) for the two ranks and \(D\) for the first ambient Hessian determinant. Write \(E\) for the determinant with rows \(1,\ldots,6\) and columns \(7,\ldots,12\) of the first Hessian on \(L_1\).
\begin{center}
\small\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
\(d\)&1&2&3&4&5&6&7&8&9&10&11\\
\midrule
\(A_0:r_-\)&2&8&18&32&50&78&112&160&216&280&352\\
\(r_+\)&3&9&19&34&55&83&119&164&219&285&363\\
\(D\)&33200&1688&1000&6710&3875&52701&61&17806&32714&56476&45232\\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
\(d\)&12&13&14&15&16&17\\
\midrule
\(A_1:r_-\)&366&434&512&594&680&770\\
\(r_+\)&371&440&515&596&683&776\\
\(D\)&55697&29325&10998&27033&23430&51785\\
\(E\)&9589&40635&17486&11290&29412&33386\\
\midrule
Order of \(A_2\)&288&324&360&396&432&468\\
\(\det A_2\)&39069&19381&23560&40108&38570&31552\\
\bottomrule
\end{tabular}
\end{center}
The lower ranks equal the row counts and the upper ranks equal the column counts. For \(A_2\) the two matrices coincide. Lift the points to integers, and use the same independent columns in the lower systems over \(\mathbb Q\). The denominators of the solution are prime to \(65537\), so the Hessian minors lift as well. On a neighbourhood where the chosen columns remain independent this solution varies rationally. All asserted nonvanishings therefore hold at general positions.
\end{proof}
\section{Moving the critical points}\label{sec:move}
The rank assertion of Theorem~\ref{th:interp} follows already. Lemma~\ref{le:reduce} first extends the six square \(A_2\) cases to all \(d\ge12\) using \(A_3\), then the six \(A_1\) cases to all \(d\ge12\), and finally \(A_0\) to every \(d\). From now on use only the lower system \(m_d=\lceil a_d\rceil-1\).

On the locus of full row rank the kernels form a vector bundle, since one can solve on any independent set of columns. Its base is open in a product of affine spaces, so its total space is irreducible. Thus finitely many separately attainable open conditions on positions and a kernel polynomial can be met together. A nonempty open set in this bundle projects to a dense set containing an open set of positions.

In dimension \(d\ge12\), take coordinates \((u,v)\) with \(u\) of length six, and \(H=\{u=0\}\). Write \(W_d\) for the polynomials of degree at most three vanishing identically on \(H\). At a critical point of a member of \(W_d\) on \(H\) the entire tangential Hessian block vanishes. In large dimensions this forces singularity. We will keep the \emph{mixed} block there and move those points as the polynomial varies. This will let us impose nonsingularity away from \(H\).

\begin{lem}\label{le:ambient}
On \(2d\) general ambient points, the \(2d^2\) gradient conditions on \(W_d\) are independent and their kernel contains a polynomial whose Hessian at the first point is nonsingular.

\end{lem}
\begin{proof}
For \(d=12\) Lemma~\ref{le:base} gives an example even with the additional constraints in \(H\). Ignoring those additional rows preserves the two required properties.

In the induction step \(d-1\to d\) write the coordinates as \((x,w)\) with \(x\) comprising the previous \(d-1\) coordinates. Specialize the \(2d-2\) old points to \(w=0\), and use two new points \((y_1,1),(y_2,1)\), where their first six coordinates \(u_1,u_2\) are linearly independent. Every polynomial in \(W_d\) has a unique expression
\[
 R(x)+w q(x)+w^2\ell(u)
\]
with \(R\in W_{d-1}\), \(q\) of degree at most two vanishing on the old \(H\), and \(\ell\) a linear form in the first six coordinates. The induction hypothesis lets \(R\) prescribe the old \(x\)-derivatives. After fixing \(R\), the remaining requirements are the values of \(q\) at the old points and the jets
\[
 q(y_i)=a_i-2\ell(u_i),\qquad
 \mathrm dq(y_i)=b_i-\mathrm d\ell\qquad(i=1,2)
\]
where the \(a_i,b_i\) are arbitrary scalars and covectors for the new derivatives in \(w,x\) after subtracting \(R\).

For \(q\) the only compatibility on these two jets is
\[
 2(q(y_2)-q(y_1))=(\mathrm dq(y_1)+\mathrm dq(y_2))(y_2-y_1).
\]
Indeed homogenize \(q\) on a \(d\)-dimensional space \(E\) with \(T=\{u=0\}\) of dimension \(d-6\). The corresponding symmetric form must vanish on \(T\times T\). Specifying the jets prescribes the two rows of the form at the affine lifts of \(y_1,y_2\). Those lifts are independent modulo \(T\). Extend them and a basis of \(T\) to a basis of \(E\). The only shared entry of the two rows is their mutual pairing, whose agreement is the displayed identity. After substitution this requires only
\[
 2\ell(u_2-u_1)=2(a_2-a_1)-(b_1+b_2)(y_2-y_1).
\]
Thus \(\ell\) can always be chosen. The nullspace of both jets consists of symmetric forms after deleting those two basis directions, vanishing on \(T\times T\), of dimension
\[
 \binom{d-1}{2}-\binom{d-5}{2}=4d-14\ge2d-2.
\]
Any linearly independent family of polynomials admits independent simple evaluations at as many general points as its size, by choosing the next point off the zero set of one still nonzero polynomial in the current kernel. The \(2d-2\) old value conditions on \(q\) are therefore independent in this nullspace. We take the old points general enough to ensure this assertion and the induction hypothesis together, also requiring the normal part \(u_*\) of the first old point to be outside \(\langle u_1,u_2\rangle\). This proves surjectivity.

Extend an old witness \(R\) with nonsingular first Hessian to vanish in gradient at all the chosen points by the surjectivity just proved for the remaining requirements. We construct a polynomial in the new gradient kernel whose only nonzero entry of the first Hessian is its last diagonal entry.

Take \(R=0\), and choose \(\ell(u_1)=\ell(u_2)=1,\ \ell(u_*)=-3\). Prescribe the zero first jet at \(x_*\), the first old point, for \(q\). At both new projected points \(y_i\) its jet must have value \(-2\) and derivative \(-\mathrm d\ell\). These three jets satisfy the pairwise compatibilities. For a new and the old point this reads \(2(-2)=-\ell(u_i-u_*)\). The three lifts are independent modulo \(T\), so the same symmetric matrix argument gives all three jets. Their nullspace has dimension
\[
 \binom{d-2}{2}-\binom{d-5}{2}=3d-12\ge2d-3,
\]
enough for arbitrary \(q\)-values at the remaining general old points. Impose zero values there. This additional generic condition is compatible with the old one because the choices of old points belong to nonempty open sets of the same irreducible parameter space. At \((x_*,0)\) the perturbation \(wq+w^2\ell\) has zero old Hessian block and zero mixed column. Its last diagonal entry is \(-6\). Adding a multiple to the extension varies its determinant with nonzero slope \(-6\det\nabla^2R(x_*)\). This proves the induction claim.

\end{proof}

The complete system \(A_1(d)\) appends to the \(2d\) ambient points the six normal derivatives at each of \(m_{d-6}\) points on \(H\). For \(Q\in W_d\) write
\[
 f_Q(v)=\big(\partial_{u_i}Q(0,v)\big)_{i=1}^6.
\]

\begin{lem}\label{le:mixed}
The matrix \(A_1(d)\) has full row rank and its kernel contains a \(Q\) with \({\rm rank}\,{\rm d} f_Q=6\) at its first constrained point of \(H\), for all \(d\ge12\) and general choices of the positions. \end{lem}
\begin{proof}
Lemma~\ref{le:base} gives the bases through \(d=17\).

In the induction step specialize as in Lemma~\ref{le:reduce} by introducing a second codimension-six coordinate space \(H'\) with a disjoint normal block. Put the first \(m_{d-12}\) points of \(H\) in \(H\cap H'\), retaining the distinguished point there, and \(2(d-6)\) of the ambient points on \(H'\). This gives a block triangular matrix with diagonal blocks \(A_1(d-6)\) and \(A_2(d)\). Indeed at \(H\cap H'\) all first derivatives on the kernel of restriction vanish. At the ambient points on \(H'\) use tangential derivatives first. The two diagonal conditions, including the Hessian condition for the first, hold simultaneously for general specialized positions by the same projection of parameter spaces as in Lemma~\ref{le:reduce}. The second block is square invertible. Every polynomial in the kernel of the restricted first block lifts to a polynomial in the full kernel. The six independent tangential derivatives of the six normal derivatives on \(H\cap H'\) remain independent as derivatives on \(H\), since their directions are tangent to \(H'\). This proves the claim. By symmetry and irreducibility of the incidence over full-row-rank systems, \({\rm d}f_Q\) has rank six at every one of the constrained points simultaneously for a general incidence.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:interp}]\phantomsection\label{pf:interp}
Now forget the points on \(H\). More precisely, on the full-row-rank locus of the ambient gradient system only, let \(\mathcal E\) consist of ambient positions together with a polynomial in its kernel. Project the incidence of the complete system on its full-row-rank locus to \(\mathcal E\). It has dense image. Indeed near the simultaneous rank-six point just obtained, each equation \(f_Q(v_j)=0\) can be solved for six coordinates of \(v_j\) upon varying \(Q\), by the implicit function theorem. Position blocks are independent, so the solutions exist simultaneously and remain on the complete full-rank locus. Thus the image contains a nonempty analytic open subset of the irreducible vector bundle \(\mathcal E\), proving Zariski density. By Lemma~\ref{le:ambient}, nonvanishing of the first ambient Hessian determinant is a nonempty open condition on \(\mathcal E\). Its pullback is therefore nonempty on the complete incidence.

Specialize \(m_{d-6}\) of the \(m_d\) points to \(H\) in the unrestricted problem. The other \(2d\) points are ambient. On this specialization full row rank follows from the triangular matrix with diagonal blocks \(A_0(d-6)\) and \(A_1(d)\). The first block requires general \(H\) points. This condition and the nonzero ambient Hessian on the full \(A_1(d)\) incidence hold simultaneously, since the incidence is a vector bundle on an open set of all positions. The resulting \(Q\) vanishes on \(H\), and so has zero gradient at all \(m_d\) points, with the first ambient Hessian nonsingular. This is the required unrestricted witness for all \(d\ge12\). For \(1\le d\le11\) use Lemma~\ref{le:base}. Returning to the bundle over unrestricted full-rank lists, permutation symmetry gives a general polynomial with all the marked Hessians nonsingular. Deleting points preserves independence and the remaining Hessian witnesses.
\end{proof}

\section{Subsets of the critical points of a cubic}\label{sec:contact}
A general \(P\in\poly_d\) has \(2^d\) distinct critical points in affine space. Indeed the homogenized gradient equations have no common point at infinity and the affine Jacobians are nonsingular for \(P=\sum_j(X_j^3/3-X_j)\). Both requirements are open by projective elimination, and B\'ezout's theorem gives the count. Over this open set the ordered choices of distinct critical points form finite unramified covers.

\begin{lem}\label{le:mon}
Analytic continuation of the critical points gives the full symmetric group on \(2^d\) letters.
\end{lem}
\begin{proof}\phantomsection\label{pf:mon}
Consider triples \((x,y,P)\) with \(x\ne y\) and both gradients zero. For fixed \(x,y\) these are \(2d\) independent linear conditions. Even a quadratic can prescribe the gradients, since a symmetric bilinear form can have arbitrary first row in a basis starting with \(x-y\). The incidence is therefore a vector bundle on the irreducible open set of distinct pairs. Its restriction over the open set of simple critical points is connected. Thus the action is doubly transitive.

To obtain one transposition, take
\[
 P=\frac{X_1^3}{3}-tX_1+\sum_{j=2}^d\left(\frac{X_j^3}{3}-X_j\right)
       +\epsilon X_1\sum_{j=2}^d c_j(X_j-1).
\]
There are no roots at infinity. Near \(\epsilon=t=0\), each sign choice \(\eta_j=\pm1\) gives a local solution of the last \(d-1\) equations with \(X_j=\eta_j\sqrt{1-\epsilon c_j X_1}\). The remaining equation is
\[
 t=X_1^2+\epsilon\sum_{j=2}^d c_j\big(\eta_j\sqrt{1-\epsilon c_j X_1}-1\big).
\]
At \(\epsilon=0\) each branch has a nondegenerate critical point at zero. For small \(\epsilon\) these persist, with critical values
\(\epsilon\sum_{j\ge2} c_j(\eta_j-1)+O(\epsilon^2)\), pairwise distinct for general \(c_j\) and small nonzero \(\epsilon\). Each neighbourhood contains two solutions with multiplicity for small parameters, accounting for all \(2^d\). A loop around just one critical value exchanges its two roots by the local square-root coordinate of Figure~\ref{fig:fold}. Double transitivity now gives every transposition.
\end{proof}

\begin{thm}\label{th:contact}
Let \(nd<N_d\). The cover of cubics with \(n\) ordered distinct critical points is irreducible and projects dominantly to the space of \(n\)-tuples. Thus for any specified dense open condition on configurations, every such choice on a general cubic satisfies it. For a general list \(\xx\) put \(K_{\xx}=\ker\ev_{\xx}\). If \(N_d-nd\ge2\), the common critical scheme of \(K_{\xx}\) is precisely the reduced list \(\xx\). A general pair of members of \(K_{\xx}\) suffices.
\end{thm}
\begin{proof}\phantomsection\label{pf:contact}
On the open set where \(\ev_{\xx}\) has rank \(nd\), the pairs \((\xx,P)\) with \(P\in K_{\xx}\) form a vector bundle of total dimension \(N_d\). Theorem~\ref{th:interp} gives a point where the differential of projection to \(P\) has zero kernel. Indeed fixing \(P\) gives the equations
\[
 \HH P(x_i)\dot x_i=0,\qquad 1\le i\le n .
\]
Hence this projection is dominant. By Lemma~\ref{le:mon} the full cover over the simple locus is irreducible, since the group acts transitively on the ordered choices. Its open part in the bundle projects dominantly to the lists. For a given proper closed exceptional set of lists, its inverse image in the cover has smaller dimension, as does its projection to the cubic coefficients. This proves the first assertion.

Mark \(n\) critical points of a general \(P\). If there is an unmarked point critical for all of \(K_{\xx}\) at the generic pair, every unmarked point has that property. Indeed the subgroup fixing the marked points permutes the others transitively, and the condition is algebraic, given by the rank of the gradient matrix with one more point. Equivalently one may apply irreducibility to the cover with one extra mark.

For general \(P\), any \(Q\in\poly_d\) critical on the full set of roots of \(\nabla P\) is a scalar multiple of \(P\). First, the quadratics of degree at most two vanishing on those roots are spanned by the \(d\) partial derivatives of \(P\). To see the dimension bound, at the sign-vector example the square-free monomials of degree at most two are linearly independent on the cube by orthogonality. This leaves dimension \(d\), and the rank persists on an open set. The partial derivatives themselves are independent there. Thus
\(\nabla Q=A\nabla P\) for a constant matrix \(A\). The requirement that \(A\HH P\) be symmetric identically admits only scalar \(A\) for general \(P\). This is another open rank condition. Take a diagonal cubic part \(\sum_j X_j^3\) and a quadratic part with every off-diagonal entry nonzero. The linear coefficients of the Hessian force \(A\) to be diagonal, and the constant part forces its diagonal entries to agree.

Consequently \(\dim K_{\xx}\ge2\) excludes every extra common root. For a general \(P\in K_{\xx}\) the roots are simple, so any subscheme cut from them is reduced. A second general member avoids each unwanted root because each imposes a proper linear condition. These conclusions descend to general lists since the pair incidence dominates them.
\end{proof}

\begin{cor}\label{co:tangent}
If \(nd\le N_d-2\), the tangent space at a general moment vector determines its support. Two general normal vectors, regarded as cubics by \eqref{eq:dual}, recover it by intersecting their critical loci.
\end{cor}
\begin{proof}
The moment image closure has dimension \(nd\) by Theorem~\ref{th:interp}. At a general smooth image point the image of the differential equals the tangent space. Its annihilator is \(K_{\xx}\), independently of the nonzero weights. Apply Theorem~\ref{th:contact}.
\end{proof}

\section{Uniqueness and the real threshold}\label{sec:real}
\begin{proof}[Proof of Theorem~\ref{th:weighted}]\phantomsection\label{pf:weighted}
First, for a general cubic there is no nontrivial relation \(\sum c_i z_i=0\) among its \(2^d\) distinct critical points \(z_i\) from any prescribed finite list of nonzero coefficient vectors. Indeed a relation holding identically for an ordering on an open set would continue along all loops. Applying a transposition and subtracting gives \((c_i-c_j)(z_i-z_j)=0\) for each pair. Thus all \(c_i\) agree. The sum of all roots is generically nonzero, as one sees by translating the sign-vector example and dropping the constant term. For each fixed coefficient vector the exceptional locus is closed on the simple locus by finiteness of the ordered cover, and proper by the argument just given.

Take \(\xx\) generic over the field generated by the prescribed weights. If a competing list exists, extend each derivation in the \(nd\) free coordinates of \(\xx\) to a field containing that list. One can kill a transcendence basis of the extension and then extend uniquely across the remaining algebraic extension by separability. Differentiating \(S_v(\boldsymbol y)=S_w(\xx)\) gives
\[
 \operatorname{im}\mathrm d S_w(\xx)\subseteq\operatorname{im}\mathrm d S_v(\boldsymbol y).
\]
The left side has dimension \(nd\) by Theorem~\ref{th:interp}. Hence \(l=n\) and the two tangent images agree. In particular both lists have distinct points, since a repetition makes two derivative blocks proportional. By \eqref{eq:dual} both lists consist of critical points of every \(P\in K_{\xx}\).

Choose a general member of this kernel. By the dominance proved in Theorem~\ref{th:contact} it avoids the finitely many exceptional relations obtained by distributing the two prescribed weight vectors among its roots and subtracting. Equality of first moments now forces the same aggregate weight at every root. This proves the assertion for a generic list. The existence of an inequivalent competitor is a constructible condition by projection, so its closure is proper. Countably many such exceptional sets have measure zero.

The quotient by permutations within equal-weight classes is generically one-to-one over the image. Its function field extension has degree one because the generic extension is finite and separable in characteristic zero. This proves birationality. For the Borel assertion one can restrict to a permutation-invariant open set of uniqueness and sort lexicographically there. The resulting injective Borel map has a Borel inverse on its image by the Lusin--Souslin theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]\phantomsection\label{pf:main}
Theorem~\ref{th:weighted} gives (i). Above equality use \eqref{eq:dual} and Theorem~\ref{th:interp} for all sublists simultaneously. The submersion theorem gives the dimension in (iii). The tangent vectors with zero velocity at a prescribed point have dimension \(\max\{(n-1)d-N_d,0\}\), strictly smaller than \(nd-N_d\). A vector outside the finite union of these subspaces is realized by a smooth curve in the fibre.

At equality write \(F=S_w\), \(N=nd=N_d\). The map is proper since the trace of the second moment is \(\sum_i w_i\|x_i\|^2\). Almost every input gives a regular value. Indeed critical values are null by Sard's theorem, and over the full-rank open set a countable cover by local inverses shows that the preimage of a null set there is null. The remaining inputs are null by Theorem~\ref{th:interp}.

Fix an attained regular value \(y\). Its fibre is compact and discrete, hence finite. All lists there have distinct rows by the proportionality of derivative blocks at a repetition. Away from the fibre put
\[
 \Phi(\xx)=\frac{F(\xx)-y}{\|F(\xx)-y\|}\in\mathbb S^{N-1}.
\]
Choose a regular value \(v\) of \(\Phi\) with negative second-moment trace and outside the images of all lists with a repeated row. Sard's theorem allows this since each repeated-row subspace has dimension \(N-d<N-1\).

The inverse image of the ray \(y+[0,\infty)v\) is closed and bounded by the trace condition. It is a smooth one-manifold away from the initial fibre by regularity of \(v\), and a half-interval near every point of the fibre by local invertibility. The permutations preserving the weights act freely on the whole manifold. Its quotient is a compact one-manifold with boundary, by choosing local charts disjoint from their distinct translates. The boundary points correspond precisely to the representations in (ii). Their number is even by the boundary count for compact one-manifolds \cite[\S4]{milnor}.
\end{proof}

\section{Why several Hessians enter}\label{sec:mechanism}
We now allow extra terms of prescribed weights, including negative weights. For Theorem~\ref{th:edit}(i) it suffices to treat every sequence \(1\le J=o(d)\). This yields an absolute \(c_*>0\). Otherwise for every integer \(i\) there would be counterexamples in arbitrarily large dimensions with \(J\le d/i\). Taking successively increasing dimensions would contradict the sequence assertion.

Lift \(x\) to \(a=(1,x)\) in \(\C^{d+1}\), and write \(H=\{0\}\times\C^d\). Products such as \(a^2f\) are symmetric products. For a list \(A\) with lifts \(a_i\) let
\[
 T_A=\sum_i a_i^2 H,\qquad
 K_A=\{P\in\poly_d:\nabla P(x_i)=0\ \text{for all }i\},
\]
where \(\poly_d\) consists of complex polynomials of degree at most three with zero constant term. In the duality with cubic forms, setting the first variable equal to one identifies \(K_A\) with the annihilator of \(T_A\) modulo constants.

\begin{thm}\label{th:weights}
There is an absolute \(c_0>0\) such that the following holds for all sufficiently large \(d\). Suppose \(1\le e\le c_0d\), \(m+e<a_d\), and
\[
 \sum_{i=1}^m w_i a_i^3=\sum_{j=1}^{m+e} c_j y_j^3
\]
for affine lifts, with both lists of nonzero complex weights prescribed. Suppose the original \(m\) points are generic over the field generated by the weights. The original lifts where the total weight on the right differs from \(w_i\) are linearly independent. There are at most \(2e\) such lifts.
\end{thm}

Differentiate the identity in the free original entries. We may complete those entries to a transcendence basis and extend the partial derivatives over algebraic extensions by implicit differentiation. This gives \(T_A\subset T_Y\), where \(Y\) denotes the competing points. The dimension cost of the extra terms is at most \(ed\) by the gradient calculation below.

Choose \(b\) competing points with lifts \(v_j\). Consider tangent relations and their derivatives against a cubic \(P\in K_Y\):
\begin{align}
 \sum_i a_i^2 f_i&=\sum_{j=1}^b v_j^2 g_j,\qquad f_i,g_j\in H,\label{eq:rel}\\
 \sum_i (\HH P(x_i)f_i)^\top {\rm d}x_i
 &=\sum_{j=1}^b (\HH P(v_j')g_j)^\top {\rm d}v_j'.\label{eq:second}
\end{align}
Here \(v_j=(1,v_j')\) and we identify \(H\) with \(\C^d\). The gradients kill the derivatives of \(f_i,g_j\). All the vectors \((\HH P(x_i)f_i)_i\) must therefore lie in the \emph{same} space of dimension at most \(bd\), the row space of the derivatives of the \(b\) points. We choose \(b=1000e\). The space of relations will then retain almost \(bd\) dimensions after any small group of rows is removed. Figure~\ref{fig:pivots} shows how to add image ranks from small projections. For two large disjoint projections we need the different argument of Section~\ref{sec:separated}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,x=1cm,y=1cm]
\node at (3.38,5.4) {Relations \(f\) on the retained rows};
\node at (11.48,5.4) {Images under simultaneous Hessians};
\foreach \shift/\width/\unit in {0/5.6/1,8.1/5.6/1}{
\begin{scope}[shift={(\shift,0)}]
\foreach \ya/\yb/\name in {3.6/4.8/{I_1},2.1/3.6/{I_2},.9/2.1/{I_3}}{
\draw[black!50] (.6,\ya) rectangle (6.2,\yb);
\node at (.22,{(\ya+\yb)/2}) {\(\name\)};}
\end{scope}}
\foreach \x/\y/\u/\v/\lab/\col in
{.6/3.6/1.45/4.8/{r_1}/inkblue,1.45/2.1/2.7/3.6/{r_2}/softteal,2.7/.9/3.4/2.1/{r_3}/treered,
8.7/3.6/10.4/4.8/{>2r_1}/inkblue,10.4/2.1/12.9/3.6/{>2r_2}/softteal,12.9/.9/14.3/2.1/{>2r_3}/treered}{
\fill[\col!17] (\x,\y) rectangle (\u,\v);
\draw[thick,\col] (\x,\y) rectangle (\u,\v);
\node at ({(\x+\u)/2},{(\y+\v)/2}) {\(\lab\)};
\ifdim\y cm>1cm\fill[\col!7] (\x,.9) rectangle (\u,\y);
\draw[\col!65,dashed] (\x,.9)--(\x,\y) (\u,.9)--(\u,\y);\fi}
\foreach \x/\y in {2.05/4.2,3.05/4.2,3.05/2.85,11.65/4.2,13.6/4.2,13.6/2.85}
\node[black!60] at (\x,\y) {\(0\)};
\draw[dotted,thick,black!65] (3.4,4.8)--(3.4,.9);
\node at (4.8,2.85) {\(\dim F\)};
\draw[->,thick] (4.32,2.5)--(3.45,2.5);
\draw[->,thick] (6.4,2.85)--node[above]{\(\HH P\)}(7.8,2.85);
\node at (3.38,.44) {\(r_1+r_2+r_3\)};
\node at (11.48,.44) {\(>2(r_1+r_2+r_3)\)};
\end{tikzpicture}
\caption{Column spaces on three successive groups of rows. After projecting to \(I_1\), keep the kernel for the next step. The zeros above each pivot block persist because the Hessians act separately on rows. Thus the dimensions gained on successive groups add, even when different groups require different cubics. Widths illustrate dimensions schematically.}\label{fig:pivots}
\end{figure}

\section{Normal derivatives on a subspace}\label{sec:normal}

We now build a configuration on which the Hessian comparison can be checked for \emph{every} subspace of codimension at most \(ed\) in \(K_A\). Work over \(\C\). In all the asymptotic estimates \(e\ge1\), \(e=o(d)\). Take a multiple \(k\) of six with \(k=O(e)\), \(k\ge6\), and put \(p=d-k\). Use coordinates \((u,v)\in\C^k\oplus\C^p\). Let \(W\subset\poly_d\) be the space of polynomials vanishing on \(u=0\). For \(P\in W\) write
\[
 f_P(v)=\left(\partial_{u_j} P(0,v)\right)_{j=1}^k .
\]
Thus \(f_P\) consists of \(k\) quadrics of degree at most two. In the construction we impose full gradients at general ambient points and only the values of these quadrics at points of \(u=0\).

\subsection{Gradients away from the subspace}

\begin{lem}\label{le:ambientedit}
Let \(l\) be even, \(l\asymp k\). In \(l+p\) variables with \(l\) normal coordinates, the homogeneous cubics vanishing on \(u=0\) prescribe all gradients at \(r\) general points whenever \(2r/l\le0.85p\).
\end{lem}
\begin{proof}
Split the \(l\) normal directions into planes. Distribute the points as evenly as possible among the planes, using within each plane \(q\le0.85p+1\) points with normal vectors \((1,\lambda_j)\) of distinct slopes. Take all tangential vectors \(v_j\) jointly general. In each plane, the two terms \(u_1T_1(v)+u_2T_2(v)\), for homogeneous quadrics \(T_i\), can prescribe at its own points the tangential gradients and both normal derivatives subject only to
\[
 v^\top \nabla_v P=2u^\top \nabla_u P .
\]
Indeed in a basis starting with the \(q\) vectors \(v_j\), the normal values prescribe the diagonal entries of both symmetric matrices. At an off-diagonal position shared by two rows the two slopes prescribe independent combinations, and the other positions meet at most one row. The free quadrics on the quotient by these \(q\) vectors still allow both normal derivatives at all other points to be prescribed. Their projections are general and the dimension \(\binom{p-q+1}2\) exceeds \(r=O(kd)=o(d^2)\). Independent evaluations on general vectors follow by successively choosing a vector where a remaining nonzero polynomial does not vanish.

At each plane the terms \(u_1^2 L(v)\) with \(L\) linear change the discrepancy \(2u^\top\nabla_u P-v^\top\nabla_v P\) by \(3L(v)\) at its own points and vanish to first order on the others. Thus the discrepancies can be prescribed first.
\end{proof}

\subsection{Several polynomials with the same critical points}

We use \(M=m_p\) and \(r=m_d-e-m_p\). Then
\[
 r=kd/3+O(k^2+e),\qquad \alpha=a_d-m_d=a_p-m_p\in[1/6,1].
\]
For the estimates in this section take \(k\ge e\). Write \(E\) for the kernel in \(W\) of the gradients at the \(r\) general ambient points. Let \(E_0\subset E\) impose \(f_P(v)=0\) also at \(M\) general points of \(u=0\), independent of the ambient positions. By Lemma~\ref{le:ambientedit},
\begin{equation}\label{eq:size}
 \dim E=N_d-N_p-rd=kM+ed+\alpha k.
\end{equation}

\begin{lem}\label{le:normal}
Fix a positive integer \(h\), independent of \(d\). For sufficiently large \(d\),
\[
 \dim E_0=ed+\alpha k.
\]
For any \(h\) independent \(P_i\in E_0\) the \(hk\) coordinate quadrics of the \(f_{P_i}\) are independent. Over the field of the \(r\) ambient positions the tuple of polynomials has transcendence degree at least \(hkM\).
\end{lem}

The last assertion compares the tuple with \(h\) free members of \(E\). It loses only \(h(ed+\alpha k)\) parameters even if the polynomials were chosen after the entire list was known.

\begin{proof}\phantomsection\label{pf:normal}
Write \(F\) for the field generated over \(\Q\) by the ambient positions. We count parameters by transcendence degree. Every nonzero quadric through the \(M\) general points has quadratic part of rank \(>2hk\). Otherwise it can be specified using \(2hk p+p+1=o(d^2)\) parameters, by writing its leading part as a sum of squares, whereas each point satisfying it loses at least one parameter and \(M\sim d^2/6\). For any \(t\le hk\) independent such quadrics their common zero set has dimension at most \(p-t\). At points of full gradient rank this follows by differentiation. All other points lie in the critical locus of a nonzero linear combination. Given the coefficients up to scale, the affine linear gradient equations have rank \(>2hk\), so allowing \(t-1\) parameters still gives the bound.

The map \(P\mapsto f_P\) on \(E\) is injective. When \(f_P=0\), only \(u^2\) times affine functions of \(v\) and cubic terms in \(u\) remain. The \(v\)-derivatives are homogeneous quadrics on \(u\), forced to vanish identically by \(r\gg k^2\) general evaluations (here \(r/k^2\to\infty\)). The remaining \(u\)-derivatives are forced to vanish in the same way.

Let \(t\) be the dimension of the span of the \(hk\) quadrics. By the zero-set estimate, given the tuple, each of the \(M\) points costs at most \(p-t\) parameters. Hence
\begin{equation}\label{eq:low}
 \trdeg_F(P_1,\ldots,P_h)\ge tM.
\end{equation}
We show that \(t<hk\) is impossible.

Regard the coefficients of the vector of quadrics as columns in \(\C^h\otimes\C^k\). Their span \(D\) has dimension \(t\). Specify it and a change of basis in \(\C^h\) at a cost \(O((hk)^2+h^2)=o(d^2)\). In the new order, after fixing the preceding polynomials, differences of choices of \(f_{P_i}\) take values in a fixed space of dimension \(j_i\) in \(\C^k\). This space is the projection onto coordinate \(i\) of the part of \(D\) with preceding coordinates zero. In particular \(\sum_i j_i=t\).

If \(t<hk\), the basis can be chosen to have some \(0<j_i<k\). Indeed if every such successive projection is zero or full in every basis, then \(D=B\otimes\C^k\) for some \(B\subset\C^h\). To see this, argue by induction on \(h\). The kernel of any first projection has the same property in the smaller space. If \(D\) contains some line tensored with \(\C^k\), split that summand off by choosing the first coordinate along the line and apply induction to the kernel. Otherwise every first projection has zero kernel by induction, so for \(D\ne0\) every nonzero coordinate functional induces an isomorphism \(D\to\C^k\). For \(h\ge2\) a pencil of two such maps has a singular member over \(\C\), a contradiction. This proves the assertion. A proper \(B\) would force a nonzero combination of the \(P_i\) to have zero \(f_P\).

It remains to count the choices at each step. A zero projection costs nothing by injectivity, and a full one costs at most \(kM+ed+\alpha k\). For \(0<j=j_i<k\) we show that the cost is at most
\begin{equation}\label{eq:saving}
 jM-d^2/1000 .
\end{equation}
For differences in that fibre, \(f_P\) takes values in a given \(j\)-space. We prove a saving proportional to the smaller of \(j\) and \(k-j\), since an error of order \(k^2d\) would swamp the saving at either end.

\paragraph{At most nine tenths of the normal directions.}
Suppose \(j\le 9k/10\). Change the normal coordinates so that \(f_P\) uses just the first \(j\) entries, with corresponding variables \(u'\), and call the remaining variables \(u''\). This change costs \(O(k^2)\) parameters. The transformed ambient array still has at least \(r-O(k^2)\) jointly general rows. Indeed, over the field of the change its transcendence degree is at least \(rd-O(k^2)\). Delete every row containing a coordinate outside a transcendence basis chosen from the array.

Specify all coefficients involving \(u'\), apart from the terms \(\sum_{a\le j} u'_a T_a(v)\) with homogeneous quadrics \(T_a\). This costs \(O(jkd)=o(jd^2)\). In the tangential gradient equations the remaining homogeneous system has the form
\[
 \sum_{a\le j}u'_a\nabla T_a(v)+L(u'',u'')=0 ,
\]
where \(L\) is a vector of homogeneous quadrics. After eliminating \(L\), we can bound the rank on the \(T_a\) by using \(\binom{k-j+1}2\) of the general rows to solve for \(L\). To certify a lower bound, specialize just these rows to \(u'=0\) with general \(u''\). The corresponding evaluation matrix for \(L\) is invertible, so a rank lower bound on the remaining equations holds for the general rows as well. No other coefficients need to be counted, since \(f_P\) determines \(P\).

There are at least \(kp/3-O(k^2+e)\) rows left for large \(d\). For even \(j\), split the directions into pairs as in Lemma~\ref{le:ambientedit}, using up to \(p\) rows per pair. Each gives \(p\) independent equations by the two distinct slopes at a shared off-diagonal entry. For odd \(j\) use \(\lfloor 2p/3\rfloor\) rows for a singleton first. On a symmetric matrix, prescribing its products with \(a\) independent vectors has rank \(pa-\binom a2\). The singleton thus loses \(2p^2/9+O(p)\) equations relative to \(p\) per row. With the rest assigned to pairs, the lower bounds divided by \(p^2\) are
\[
 \min(k/3-O(k^2/p),j/2),\qquad
 \min(k/3-2/9-O(k^2/p),j/2-1/18-O(1/p)),
\]
respectively. Both bounds exceed \(j/3+j/100\) for large \(d\). Indeed \((k-j)/3-2/9\ge (k-j)/9\ge j/81\), and \(k^2/p=o(k-j)\). Subtract this rank from \(j\binom{p+1}2\), using \(M=p^2/6+O(p)\), to obtain \eqref{eq:saving}.

\paragraph{Fewer than one tenth missing.}
Put \(a=k-j<k/10\). We show that prescribing the \(a\) omitted quadrics has rank at least
\[
 a\binom{p+1}2-O(akd)
\]
on \(E\). A change putting the \(a\) omitted directions first can be made with \(O(ak)\) parameters, by completing a basis with coordinate vectors. Start with \(\sum_{i\le a}u_i T_i(v)\). Among the remaining \(j\) normal directions use the largest even number \(l\le j\). Impose zero derivatives in the \(k-l\le a+1\) unused directions at all ambient points, at cost at most \((a+1)r\). At least \(r-O(ak)\) rows of the changed array are jointly general. On these, correct the \(l+p\) derivatives with homogeneous cubics using only the \(l\) directions and \(v\), vanishing when those \(l\) directions vanish. Lemma~\ref{le:ambientedit} applies since \(l\ge5k/6\) and \(2r/l<0.85p\) for large \(d\). Indeed \(l\ge0.9k-1\) suffices for \(k\ge18\) and the only smaller case is \(k=12,\ l=10\). Impose any remaining gradients at cost \(O(akd)\). The omitted quadrics are unchanged, proving the rank bound. Subtract it from \eqref{eq:size} to obtain \eqref{eq:saving}, since \(ed=o(d^2)\).

The total excess from full steps is at most \(h(ed+\alpha k)=o(d^2)\). A single partial step would contradict \eqref{eq:low}, proving \(t=hk\). Finally \eqref{eq:size} gives \(\dim E_0\ge ed+\alpha k\). Take one nonzero member with general coefficients in a basis of \(E_0\) over the field of all positions. The joint transcendence degree over \(F\) of this member and the \(M\) positions is \(Mp+\dim E_0\), and is at most \(\dim E+M(p-k)\) by the zero-set estimate. This proves equality.
\end{proof}

Consequently the gradient matrix on this specialization of \(m_d-e\) points has full row rank. First prescribe the tangential gradients at \(u=0\) by Theorem~\ref{th:interp} in dimension \(p\). On \(W\) the preceding dimension count gives all the remaining rows independently.

\section{Expansion on two disjoint sets of rows}\label{sec:separated}
The next argument concerns ordinary symmetric matrices. It provides a fixed number of matrices per row, independent of the number of rows. We need this uniformity since Lemma~\ref{le:normal} allows the number of normal directions to grow as \(o(d)\) when the number of cubics stays fixed.

\begin{lem}\label{le:quantum}
There is an absolute odd integer \(h\ge 1000\) with the following property. On \(L=\bigoplus_{i=1}^s\C^N\), for \(N\) large and \(s\le N^2\), there are \(h\) block diagonal matrices \(Z_a\) with symmetric unitary blocks, including the identity, such that for every \(t\)-space \(F\subset L\) and partition of the rows into two sets with projection ranks \(t_1,t_2\),
\begin{equation}\label{eq:quantum}
 \dim\sum_{a=1}^h Z_a F\ \ge\ t+(t_1+t_2-t)/16 .
\end{equation}
\end{lem}

\begin{proof}\phantomsection\label{pf:quantum}
By Pisier's theorem on separated quantum expanders \cite[Definition~1.1 and Theorem~1.3]{pisier}, with both parameters \(1/2\), we can choose a fixed, sufficiently large integer \(n_0\) and \(s\) tuples \((U_{ia})_{a\le n_0}\) of \(N\) by \(N\) unitary matrices. Their number can be exponential in \(N^2\). On the matrices with Hilbert--Schmidt norm, the map
\[
 X\longmapsto n_0^{-1}\sum_a U_{ia}XU_{ja}^*
\]
has norm at most \(1/2\) for \(i\ne j\), and has this bound on traceless matrices for \(i=j\). Thus with \(U_a=\bigoplus_i U_{ia}\), the average conjugation fixes the block scalars and contracts their orthogonal complement by a factor at most \(1/2\).

Write each \(U_{ia}\) as a product of two symmetric unitaries. A unitary diagonalization \(W\Lambda W^*\) gives the factors \(W\Lambda W^\top,\overline W W^*\). Use the two block diagonal factors of each \(U_a\) and the identity as our \(h=2n_0+1\) matrices. Let \(P\) be the orthogonal projection onto \(F\), with \(w_i=\tr P_{ii}\). The squared Hilbert--Schmidt norm of its component among the block scalars is \(\sum_i w_i^2/N\). Consequently
\[
 \frac1{n_0}\sum_a\|(1-P)U_aP\|_{\rm HS}^2
 =t-\frac1{n_0}\sum_a\tr(PU_aPU_a^*)\ \ge\
 \tfrac12\left(t-\sum_i w_i^2/N\right).
\]
If \(\dim\sum Z_a F=t+r\), then \((1-P)Z_aP\) has rank at most \(r\) and operator norm at most one. Inserting \(P+(1-P)\) between the two factors of each \(U_a\) bounds the left side by \(4r\).

The row traces can be adjusted without changing \(r\), as in Figure~\ref{fig:balance}. In a matrix whose columns form a basis of \(F\), choose a nonzero maximal minor using \(t_1\) coordinates in the first set, and another using \(t_2\) in the second. Such choices follow by extending independent rows. Let \(u,v\in[0,N]^s\) count the coordinates used in each block by these minors. Multiplying each block by a positive scalar commutes with all \(Z_a\). We can make the trace vector \(w\) arbitrarily close to \(w_*=(u+v)/2\) by such scalings.

Indeed scale block \(i\) by \(e^{x_i/2}\) and write \(C(x)\) for the resulting basis matrix. Then \(w\) is the gradient of
\[
 \log\det(C(x)^*C(x))=\log\sum_z c_z e^{\langle z,x\rangle},
\]
by the projection formula \(P=C(C^*C)^{-1}C^*\). Here the \(c_z>0\) are sums of squared moduli of minors grouped by their counts, by Cauchy--Binet. Subtract \(\langle w_*,x\rangle\) from this logarithm. The resulting function is bounded below by the two chosen terms. Add \(\eta\|x\|^2\) and minimize. At the minimizer \(\eta\|x\|^2=O(1)\) by comparison with zero, so \(w-w_*=-2\eta x\to0\) as \(\eta\downarrow0\).

For \(y=(u_i+v_i)/2\), one has \(y(1-y/N)\ge |u_i-v_i|/4\). The two groups give \(\sum_i|u_i-v_i|\ge 2(t_1+t_2-t)\). Taking limits in the bound for \(4r\) proves \eqref{eq:quantum}.
\end{proof}

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
\foreach \o/\a/\t/\l in {0/0.25/{(x,x/4)}/{(16N/17,N/17)},8.11/1/{(x,x)}/{(N/2,N/2)}}{
  \begin{scope}[shift={(\o,0)}]
    \node at (3.56,4.63){\(F=\{\t:x\in\C^N\}\)};
    \draw[->,black!48] (.55,.79)--(3.70,.79) node[right,black] {\(H_1\)};
    \draw[->,black!48] (.55,.79)--(.55,4.04) node[above,black] {\(H_2\)};
    \draw[black!32,densely dotted] (.55,.79) ++(2.68,0) arc (0:90:2.68);
    \draw[inkblue,line width=1.2pt,->] (.55,.79)--++(2.8,{2.8*\a});
    \pgfmathsetmacro\xx{.55+2.68/sqrt(1+\a*\a)}
    \pgfmathsetmacro\yy{.79+2.68*\a/sqrt(1+\a*\a)}
    \draw[softteal,dashed] (.55,\yy)--(\xx,\yy)--(\xx,.79);
    \fill[inkblue] (\xx,\yy) circle (2.55pt);
    \foreach \u/\v/\c/\lab in {4.88/{1/(1+\a*\a)}/inkblue/1,5.93/{\a*\a/(1+\a*\a)}/softteal/2}{
      \draw[black!35] (\u,.79) rectangle ++(.68,2.68);
      \fill[\c!72] (\u,.79) rectangle ++(.68,{2.68*\v});
      \node at ({\u+.34},.48) {\(w_{\lab}\)};
    }
    \node at (4.83,3.79){\(N\)};
    \node at (3.56,-.20){\((w_1,w_2)=\l\)};
  \end{scope}
}
\draw[thick,->,treered] (7.07,2.25)--(8.38,2.25);
\node[treered] at (7.71,2.61){\(\times 4\)};
\end{tikzpicture}
\caption{Both projections have rank \(N\), yet the first subspace is close to one summand. Rescaling its second coordinate by four preserves every block diagonal image rank. The bars give the traces of the diagonal blocks of the orthogonal projection. After balancing, \(N-(w_1^2+w_2^2)/N=N/2\), forcing at least \(N/16\) new dimensions in Lemma~\ref{le:quantum}.}\label{fig:balance}
\end{figure}

\subsection{Projection of a family of symmetric matrices}
We will have Hessian blocks lying in a family of small codimension. We need to vary a large principal submatrix in each block simultaneously.

\begin{lem}\label{le:compress}
Let \(X\) be an irreducible complex algebraic variety in a product of spaces of symmetric bilinear forms on vector spaces \(V_i\). At a smooth point of \(X\), suppose the projection of its conormal space to each \(\Sym^2 V_i\) has dimension at most \(c\). There are subspaces \(W_i\subset V_i\) of codimension at most \(2\lceil\sqrt c\rceil\) for which the restrictions of the forms in \(X\) are Zariski dense in the full product of spaces of symmetric forms on the \(W_i\).
\end{lem}
\begin{proof}
For \(B\subset\Sym^2 V\) of dimension at most \(c\), we find \(W\) of the stated codimension with \(B\cap\Sym^2 W=0\). Regard tensors as symmetric maps \(V^*\to V\). Intersect \(B\) successively with the equations \(T\lambda=0\), choosing \(\lambda\) of maximal evaluation rank on the current space. As long as this rank is at least \(\lceil\sqrt c\rceil\), at most \(\lceil\sqrt c\rceil\) such moves suffice. Stop when the space is zero or the maximal rank is smaller.

In the latter case let the current space be \(B'\), choose a maximizing \(\lambda\), and set \(U=B'\lambda\). For \(T\in B'\) killing \(\lambda\), every \(T\mu\) lies in \(U\). Indeed the evaluation maps at \(\lambda+z\mu\) have constant rank near zero. Extend \(T\) locally to a differentiable family in their kernels by solving with a fixed invertible minor. Differentiation gives \(T\mu=-T'(0)\lambda\). Hence after this one step every remaining tensor lies in \(\Sym^2 U\), and \(\dim U\) more evaluations suffice. The common kernel in \(V\) of the chosen functionals gives \(W\).

Apply this to each projected conormal. The conormal meets the direct sum of the \(\Sym^2 W_i\) trivially, so the differential of restriction on \(X\) is onto. This proves density.
\end{proof}

\section{Uniform estimates for simultaneous Hessians}\label{sec:local}
For a set of indices \(I\) and a vector space \(Q\) of polynomials write
\[
 \mathcal H_I(Q)F
   =\spn\{(\HH P(x_i)f_i)_{i\in I}: P\in Q,\ f\in F\}
   \subseteq H^I,\qquad F\subseteq H^I .
\]
Fix \(h\) from Lemma~\ref{le:quantum} and take
\[
 b=1000e,\quad B=bd,\quad R=1000e,\quad s=4000b,\quad
 k=6hs,\quad q=\lfloor d/1000\rfloor .
\]
The constants simplify the comparisons.

\begin{thm}\label{th:local}
For \(e\ge1,\ e=o(d)\), let \(A\) be a general list of \(m_d-e\) points. For sufficiently large \(d\) the following hold simultaneously for every \(Q\subset K_A\) of codimension at most \(ed\), on any set \(I\) of at most \(s\) rows. Write \(t=\dim F\).
\begin{enumerate}[nosep,label=\textup{(\roman*)}]
\item If \(R\le t\le q\), then \(\dim\mathcal H_I(Q)F>2t\).
\item If \(t\le B\), then \(\dim\mathcal H_I(Q)F>t-B/1000\).
\item If \(t\le B\) and \(I\) splits into two sets on each of which the projection of \(F\) has rank at least \(0.98B\), then \(\dim\mathcal H_I(Q)F>B\).
\end{enumerate}
\end{thm}

\subsection{The Hessians at marked ambient points}
Use the specialization of Section~\ref{sec:normal}. Put the \(s\) selected points among the \(r\) ambient points, padding \(I\) with zero components of \(F\) when necessary. Their \(u\)-vectors are independent. By changing the normal basis and shearing \(v\) by a linear function of \(u\), put them at \((e_i,0)\) for \(1\le i\le s\). This preserves \(u=0\) and the ranks, with the corresponding changes on vectors and covectors. The other ambient points are still general over the marked ones. Write \(V=\C^p\).

Use the polynomials
\begin{equation}\label{eq:jetfree}
 \sum_{i\le s}u_i T_i(v)
 +\sum_{i\le s}u_i(u_i-1)L_{ii}(v)
 +\sum_{\substack{i<j\le k\\i\le s}}u_i u_j L_{ij}(v)
\end{equation}
with homogeneous quadrics \(T_i\) and linear forms \(L_{ij}\). Their gradients vanish at the marked points. Impose zero in the first \(s\) normal derivatives at the other ambient points. We can correct all remaining gradients by a homogeneous cubic in \((u_{s+1},\ldots,u_k,v)\) vanishing when the indicated normal coordinates vanish, by Lemma~\ref{le:ambientedit} with \(2(r-s)/(k-s)<0.85p\). These corrections vanish through second order at every marked point.

In particular the image of \(E\) in the \(s\) symmetric \(V\times V\) blocks contains a product of linear subspaces, each of codimension at most \(r\). Indeed set the linear forms to zero and take each \(T_i\) to vanish at the tangential vectors of all unmarked ambient points. The total codimension across all blocks could exceed \(d^2\), which is why we keep the individual bounds.

\begin{proof}[Proof of Theorem~\ref{th:local}]\phantomsection\label{pf:local}
On this specialization \(Q\cap E_0\) has dimension at least \(\alpha k\ge h\). Choose \(h\) independent members \(P_a\) there. By Lemma~\ref{le:normal}, over the field of ambient positions this tuple costs at least
\begin{equation}\label{eq:budget}
 hkM=h\dim E-h(ed+\alpha k)
\end{equation}
parameters. In particular it loses only \(o(d^2)\) from the full space \(E^h\).

\paragraph{Small projections.}
Suppose (i) fails. Write \(F\) as the image of an injection \(C:T\to H^s\) from a \(t\)-space \(T\), with blocks \(C_i\). The map
\[
 (f_a)_{a\le h}\longmapsto
 \left(\sum_a\HH P_a(x_i)C_i f_a\right)_{i\le s}
\]
on \(\C^h\otimes T\) has kernel \(U\) of codimension at most \(2t\). We first restrict \(T\) so that the equations from \(U\) use many of the directions in each individual block.

For \(A'\subset T^*\) a subspace, let \(\rho(A')\) be the dimension of the image of \((\C^h)^*\otimes A'\) in \(U^*\). Minimize \(\rho(A')-h\dim A'/2\), and denote a minimizer by \(A_0\). Since the value at zero is zero and \(\rho(A_0)\ge h\dim A_0-2t\), we have \(\dim A_0\le4t/h\). Replace \(T\) by \(T'=A_0^\perp\), \(U\) by \(U'=U\cap(\C^h\otimes T')\), and \(C_i\) by its restriction. The projected image of \(U'\) under \(1\otimes C_i\) has dimension at least \(h\ell_i/2\), where \(\ell_i=\rank(C_i|_{T'})\). Indeed its dimension is
\[
 \rho(A_0+\im C_i^*)-\rho(A_0)
 \ \ge\ (h/2)\dim((A_0+\im C_i^*)/A_0)
\]
using the original \(C_i\) in this display. This follows by duality since the forms on \(U\) vanishing on \(U'\) are precisely the image of \((\C^h)^*\otimes A_0\).

Choose a basis of \(T'\). Specifying the restricted matrices and \(U'\) now costs at most
\[
 (d+t)\sum_i\ell_i+2ht^2,\qquad \sum_i\ell_i\ge(1-4/h)t .
\]
The second cost uses codimension at most \(2t\) for \(U'\). We claim that, for these fixed choices, the equations on \(E^h\) have rank at least
\begin{equation}\label{eq:many}
 (hd/10)\sum_i\ell_i .
\end{equation}
Retain just the \(V\)-coordinates of the outputs. Project the subspace \((1\otimes C_i)U'\) to the \(h\) tangential inputs and to the \(h\) normal inputs separately, with respective ranks \(a_i,c_i\). Thus \(a_i+c_i\ge h\ell_i/2\).

Before imposing gradients at unmarked points, the quadrics in \eqref{eq:jetfree} alone give at least \((p-q)\sum_i a_i\) independent equations. At each \(i\) the tangential inputs lie in \(h\) copies of a subspace \(V_i\) of dimension at most \(\ell_i\le q\), the tangential projection of \(\im C_i\). The rectangular blocks from \(V_i\) to the dual of a complement are free, even with symmetry. The \(L_{ij}\) alone give at least \(p\sum_i c_i/2\) equations. For each tangential output coordinate, the coefficients for row \(i\) form the space obtained by multiplying each of the \(h\) normal inputs by \(e_i\) in the symmetric algebra. Its dimension is \(c_i\). Row-reduce bases in one common order on the monomials with the tuple index attached. Each leading monomial occurs in at most two row bases, from \(e_i e_j=e_j e_i\), and distinct leading monomials give independent vectors. Taking the larger lower bound yields at least \((p-q)h\sum_i\ell_i/8\).

To correct the \(s\) normal derivatives at unmarked points, add arbitrary quadrics on \(V/V_i\) to each \(T_i\) without changing these outputs. Their evaluations at the unmarked tangential vectors \(z_j\) have deficiency at most \(2\ell_i\). Indeed a relation among the projected squares gives a combination of the \(z_j^2\) of rank at most \(2\ell_i\), by deleting at most \(\ell_i\) rows and columns in an adapted basis. Such a combination uses at most \(2\ell_i\) terms. A support of size less than \(p\) consists of independent vectors. On a larger support the derivatives in the active general vectors span every symmetric matrix, whereas the coefficients and a representation by \(2\ell_i\) squares cost at most \(r+2\ell_i p<\binom{p+1}2\) parameters. Differentiating would force the dimension of this span to be at most that cost. A general linear combination of relations has their joint support, proving the deficiency bound.

Thus we lose at most \(2h\sum_i\ell_i\) equations. Correcting the remaining gradients as after \eqref{eq:jetfree} proves \eqref{eq:many}. This violates \eqref{eq:budget} since
\[
 (hd/10)\sum_i\ell_i >
 (d+t)\sum_i\ell_i+2ht^2+h(ed+\alpha k)
\]
by \(1000e\le t\le d/1000\) and \(h\ge1000\). Failure of (i) is closed on the locus of full gradient rank. Indeed impose the inclusion into a \(2t\)-space on Grassmannians for this space, \(F\), and \(Q\) of codimension \(ed\), then project from these projective parameter spaces. Thus (i) holds for general positions.

\paragraph{Two large projections.}
The lower bounds on projection ranks in (iii) can fail in a limit. We take a closure in the space of matrices before specializing the points.

For this proof, call an \(h\)-tuple of block diagonal symmetric matrices bad if it fails (ii) or (iii) for some \(F\), using the span of its \(h\) images in place of \(\mathcal H_I(Q)F\). This defines a constructible set over \(\Q\) by elimination, with the finite choices of partition and dimensions understood. Its Zariski closure \(\mathcal B\) is also its Euclidean closure over \(\C\), since a Zariski open dense subset of an irreducible variety is Euclidean dense. The set and closure are invariant under simultaneous changes of basis by congruence within each row.

Suppose our selected tuple of Hessians belongs to \(\mathcal B\). Project all tuples to the symmetric \(V\times V\) blocks and write \(Y\) for the Zariski closure of the projection of the bad set. Denote the linear image of \(E^h\) in these blocks by \(L_0\). The projected tuple lies in \(Y\cap L_0\) and has transcendence degree at least \(\dim L_0-h(ed+\alpha k)\), by \eqref{eq:budget} and the dimension of the kernel of projection. Thus some irreducible component \(X\) of this intersection has codimension at most \(h(ed+\alpha k)\) in \(L_0\). At a smooth point its conormal in the product projects into each symmetric tensor space with dimension at most
\[
 r+h(ed+\alpha k)=o(d^2).
\]
Indeed the conormal of \(L_0\) itself has projected dimensions at most \(r\) by the product of subspaces obtained after \eqref{eq:jetfree}.

Lemma~\ref{le:compress} now makes the restrictions of \(X\) to subspaces of codimension \(o(d)\) in each block Zariski dense in the full product there. These subspaces may depend on the row and the tuple index \(a\), and are fixed as the points of \(X\) vary. The restrictions of bad tuples are therefore dense as well, first in the Zariski topology and then in the Euclidean topology by constructibility. In each row the intersection of the \(h\) subspaces still has codimension \(o(d)\) in \(H\), since \(h\) is fixed and \(k=o(d)\). Keep only this intersection, choosing one common basis in each row.

Consequently, for any prescribed tuple of symmetric matrices on the full rows, one can approach that tuple arbitrarily closely by tuples obtained from bad ones by changing \(o(d)\) rows and columns per block in the adapted bases. Indeed leave the large principal submatrices unchanged and fill the remaining entries from the prescribed matrices. This changes the dimension of the span of the \(h\) images of \emph{any} \(F\) by at most \(ho(sd)=o(B)\), by the rank bound for each difference.

Take the prescribed matrices from Lemma~\ref{le:quantum}. Along such a sequence of modified tuples use a witnessing \(F\) for each original bad tuple, passing to a subsequence fixing the failure type and dimensions. For (ii) the image ranks are at most \(t-B/1000+o(B)\). For (iii) they are at most \(B+o(B)\), with \(t_1,t_2\ge0.98B\). Before taking limits, scale each witness as in Lemma~\ref{le:quantum} so that its row traces approach \((u+v)/2\), where the two integer count vectors may also be fixed on a subsequence. This scaling commutes with the modified tuples. By compactness of the complex Grassmannian take a limit of the scaled witnesses. The upper bounds on the image ranks persist by minors. In (ii) the identity already gives rank \(t\). In (iii) the limiting projection has the prescribed traces, so the trace calculation in Lemma~\ref{le:quantum} gives rank at least
\[
 t+(t_1+t_2-t)/16\ \ge\ (0.98+0.98/16)B .
\]
Both conclusions are impossible for large \(d\). The terms denoted \(o(B)\) above are uniform rank bounds depending on \(d\), while the Euclidean limits are taken for each fixed \(d\).

This excludes membership in \(\mathcal B\) at the specialization. On the full gradient rank locus the existence of a \(Q\) of codimension \(ed\) whose every \(h\)-tuple has Hessians in \(\mathcal B\) is closed. In local bases the defining polynomials must vanish identically on \(Q^h\), and the Grassmannian projection is proper. A failure of (ii) or (iii) would imply this condition. Intersecting the resulting finitely many dense open sets for all choices of rows proves the theorem.
\end{proof}

\section{Matching the unchanged points}\label{sec:match}
\begin{lem}\label{le:piv}
Assume the three estimates of Theorem~\ref{th:local}. Suppose \(F\) has dimension at most \(B\) and its projection after removing any at most \(s/2\) rows has dimension at least \(0.995B\). Then its simultaneous Hessian images span more than \(B\) dimensions.
\end{lem}
\begin{proof}
Start with all rows, or with the projection after one deletion of at most \(s/2\) rows. Denote the resulting dimension by \(t_0\). Choose rows one by one, each increasing the rank of the projection onto the chosen set by at least \(q\), until that rank reaches \(0.98B\) or no such row remains. This uses at most \(B/q\le s/2\) rows.

If the process stops at rank \(t<0.98B\), estimate (ii) gives at least \(t-B/1000\) image dimensions there. The kernel of that projection has dimension \(t_0-t\), and projection to each remaining row has rank below \(q\). Apply the successive projections of Figure~\ref{fig:pivots}. While the remaining dimension is at least \(R\), choose one row of rank at least \(R\) if possible. Otherwise accumulate rows increasing the projection rank until it reaches \(R\). This uses at most \(R\) rows with rank below \(2R\le q\). Keep the kernel for the next step. By (i) each group contributes more than twice its rank, and the images vanish on earlier groups. Thus we get at least
\[
 t-B/1000+2(t_0-t-R)>B
\]
dimensions. Projection of images agrees with taking images on the projection, so this lower bound holds on all rows.

If the first selection reaches \(0.98B\), delete its rows and repeat on the projection of the original \(F\) to the remaining rows. In case of a second success the union gives more than \(B\) image dimensions by (iii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:weights}]\phantomsection\label{pf:weights}
As at the start of Section~\ref{sec:mechanism}, it suffices to take \(e=o(d)\). Add identical fresh general points of weight one to both sides if necessary to reach \(m=m_d-e\). This leaves the discrepancies unchanged. Theorem~\ref{th:interp} gives \(\dim T_A=md\), so \(T_A\subset T_Y\) gives \(\dim(T_Y/T_A)\le ed\). Use Theorem~\ref{th:local} with \(Q=K_Y\).

Suppose that \(b\) of the competing lifts \(v_j\) have squares independent modulo the span of the \(a_i^2\). In \eqref{eq:rel} the space of admissible \(g\)'s has dimension at least \((b-e)d\) by the bound on \(T_Y/T_A\). Each determines a unique tuple \(f\). Write \(F\subset H^m\) for the space of these tuples. Equation \eqref{eq:second} gives
\begin{equation}\label{eq:small}
 \dim\mathcal H_{\{1,\ldots,m\}}(Q)F\le bd.
\end{equation}
Indeed we can extend a single set of derivations to a field containing a basis of the relations, and only pair the differentiated relations with \(P\) after differentiation.

After removing \emph{any} set \(I\) of at most \(s/2\) rows, the dimension \(t_0\) of the remaining projection satisfies
\[
 t_0\ge (b-e)d-b(b+s).
\]
For if \(f\) is supported on \(I\), let \(W'\) be the span of the \(a_i\) with \(i\in I\) and all \(v_j\). The part of \eqref{eq:rel} with one factor outside \(W'\) gives
\[
 \sum_{i\in I}a_i^2\otimes(f_i\bmod W')
   =\sum_j v_j^2\otimes(g_j\bmod W').
\]
Independence modulo the original squares puts each \(g_j\) in \(W'\), which proves the dimension estimate directly on the space of \(g\)'s.

Since \(b,s=o(d)\), this gives \(t_0\ge0.995B\) for large \(d\). Also \(\dim F\le B\) because the tuple \(g\) determines \(f\). Lemma~\ref{le:piv} contradicts \eqref{eq:small}.

Thus fewer than \(b\) selected right squares together with the original squares span all the right squares. Let \(U\) be the span of the selected lifts and \(l=\dim U<b\). Express any right square \(y^2\) with those generators. The original terms in the expression must have independent lifts. Otherwise their active vectors span \(\C^{d+1}\) by general position. Differentiating in their coordinates and adjoining their coefficient directions spans every symmetric matrix, since adding each radial direction completes the affine derivatives. Yet the \(m\) coefficients and at most \(b\) arbitrary squares with coefficients absorbed cost only \(m+b(d+1)<\binom{d+2}2\) dimensions.

By independence, contracting with a functional vanishing on \(U+\C y\) puts each active original in that space. For \(y\notin U\), at least one such original is outside \(U\). If its line modulo \(U\) has a unique representative among the originals, contraction by a functional killing \(U\) but nonzero on \(y\) gives \(y=a_i\) by affine normalization. At most \(l\) lines modulo \(U\) have several representatives. Otherwise choose disjoint pairs on \(l+1\) such lines and subtract proportional projections. This would give \(l+1\) independent differences in \(U\), since \(2(l+1)\le d+1\). Thus every right point off the originals belongs to a common space of dimension at most \(2l\), obtained by adding one representative per repeated line to \(U\). Contracting the original cubic identity by any functional killing this space puts every original with a discrepancy in that same space, by independence of the original squares. Their lifts are therefore independent.

To get the numerical bound, collect equal terms and move all original lines to the left. Suppose \(t\) original and \(z\) other lines remain. Split the family of cubes into connected parts, meaning that each part admits no further nontrivial partition into subfamilies with independent spans. The relation holds in each part. If a part has lift rank \(h'\) and \(t',z'\) lines on its two sides, the splitting theorem of Lovitz and Petrov \cite[Theorem~4]{LP} gives
\[
 3(h'-1)+1\le t'+z'-1 .
\]
Here \(h'\ge2\) since the lines are distinct, and \(t'\le h'\) by independence. Thus \(z'-t'\ge h'-1\ge t'/2\). Since the \(m-t\) unchanged totals each required at least one right term, \(t/2\le z-t\le e\). This proves the assertion.
\end{proof}

\paragraph{Equality for prescribed weights.}
If \(2e\) originals have a discrepancy, then every connected part of the residual relation has \(h'=t'=2,\ z'=3\), by equality in both inequalities \(z'-t'\ge h'-1\ge t'/2\). There are no right terms to spare after representing the unchanged originals and the \(z\) new lines once each. Thus all the changes replace two original terms by three on their affine line. This occurs with positive prescribed weights, even with unit original weights. Use \(e\) disjoint pairs of original lifts \(a,b\), write \(v(t)=a+(t-1)(b-a)/2\), and replace \(a^3+b^3\) by
\[
 \tfrac14v(0)^3+\tfrac32v(2)^3+\tfrac14v(4)^3.
\]
The identity follows from the vanishing fourth difference of the cubic \(v(t)^3\).

\begin{proof}[Proof of Theorem~\ref{th:edit}(i)]\phantomsection\label{pf:upper}
First suppose \(n\ge4J\). Pad edits by replacing points by themselves. Apply Theorem~\ref{th:weights} with \(m=n-J,\ e=2J\), moving the first insertions to the right with negative signs. Equality of \(S\) for the two length-\(n\) lists is equivalent to equality of sums of lifted cubes, since their constant coordinates agree. Cancel common edited rows, giving priority to untouched originals on both sides. Every untouched original left on the first side has a discrepancy in the weight comparison. These points have independent lifts. The same holds on the other side when its originals are generic.

In each connected part of the residual family the constant coordinate gives equal lengths \(M'\) on the two sides. We have \(M'\ge4\), since otherwise projection to a line separating the finitely many distinct points and Newton's identities would force equality. If the lifts have rank \(h'\), the splitting bound now gives
\[
 3(h'-1)+1\le 2M'-1,\qquad h'\le 3M'/4 .
\]
At most this many points on either generic side are untouched. Thus the residual length \(r'\) is at most \(4a\) if \(a\) first insertions remain. In the one-sided assertion at most \(J+r'-a\le4J\) original rows are missing. With two generic lists and \(a'\) second insertions remaining, \(r'\le4\min(a,a')\), and at most \(2J-a-a'\) cancelled pairs use an insertion. The same bound follows.

For sharpness, map three vertices of a square affinely to three generic observations and insert the fourth vertex in place of an unrelated row. Rotate the square before applying the map on the other side, using cosine \(3/5\) and sine \(4/5\). Central symmetry and the second moment give equality through degree three. The second triple is obtained from the first by an invertible rational linear transformation, since both triples are affine bases of the plane. The discarded rows can be chosen freely. Repeating on disjoint groups of four loses \(4J\) rows.

For \(n<4J\), form as many groups of four as possible. With one remaining row, replace it on both sides by the same point. With two, retain one row on each side and insert the retained row of the other side. Both constructions allow disjoint originals. For \(n=3\) and \(J\ge2\) combine them. For \(n=3,\ J=1\), Newton's identities force identical edited lists up to order, so the originals share at least one point. Adjoin a common row to the two-row construction to attain one.

If three rows remain and \(n\ge7\), combine them with the last group of four. Use two disjoint regular heptagons on the circle, one rotated by \(\pi/7\), and send each angle \(\theta\) to
\[
  (\cos\theta,\sin\theta,\cos2\theta,\sin2\theta).
\]
All monomials of degree at most three have frequencies at most six, so both seven-point sums agree. Any five images form an affine basis of \(\R^4\), since a nonzero trigonometric polynomial of degree two has at most four distinct zeros modulo \(2\pi\). Use the affine map taking five images in the first list to generic points. The corresponding five in the second are generic as well, by an invertible linear change with algebraic coefficients. In each list insert the two remaining images in place of fresh discarded observations. This uses two edits on seven rows and gives disjoint originals.

For the one-sided minimum when \(n\le3\), Newton's identities recover the edited list, giving the claim. When \(4\le n<4J\) use the squares and the heptagon as above, replacing any single leftover row. To deal with two remaining rows group them with the last four and use the six vertices of a regular octahedron, together with a rotation sharing none of the vertices. Both have the same sums through degree three by central symmetry and equality of the second sums. Apply the same affine map on both sides, taking four affinely independent vertices of the first octahedron to generic observations. Insert its two other vertices for two fresh rows. The rotated octahedron then gives a representation avoiding every original observation.
\end{proof}

\paragraph{All extremal pairs.}
Suppose \(n\ge4J\) and the two originals in part~(i) share exactly \(n-4J\) points. Then \(a=a'=J\) and \(r'=4J\), by the bounds on \(r'\) and the cancelled pairs. Equality in \(h'\le(2M'+1)/3\le3M'/4\) therefore holds throughout. Each residual part has four points on either side in a common affine plane, three of them untouched on each side. We show that both quadruples are parallelograms.

Subtract the common centre and write the four vectors as
\[
 u+v+w,\quad u-v-w,\quad -u+v-w,\quad -u-v+w.
\]
One obtains \(u,v,w\) by taking half the first vector plus half each successive vector. In symmetric products the second and third sums are \(4(u^2+v^2+w^2)\) and \(24uvw\). If \(uvw\ne0\), unique factorization determines the three lines with multiplicity. For distinct lines the three squares are independent on the plane, so the second sum fixes each factor up to sign. For a repeated line the second sum fixes the transverse factor up to sign and the sum of the squared coefficients on the repeated line. The third sum then fixes the product of those coefficients up to the same sign as the transverse factor. Thus again the factors are determined up to permutation and sign changes with sign product one. These operations preserve the quadruple, contradicting cancellation. Hence one factor vanishes on each side and the two quadruples are parallelograms. Their common positive definite second sum on the plane makes both squares under the same invertible affine change of coordinates.
\section{Disjoint lists at the first possible size}\label{sec:opposite}

Write the equation as
\begin{equation}\label{eq:equate}
 S(A)+S(U)=S(B)+S(V)
\end{equation}
where \(A,B\) have \(n-J\) points each and \(U,V\) have \(J\). For the projection of its solution set onto \(A\) to be a submersion it is enough that the gradient matrix on \(B,U,V\) have full column rank. We want the same with \(A\) and \(B\) interchanged. The extra point from the opposite side in the next calculation is what makes the two ranks possible.

\begin{lem}\label{le:ten}
In \(\R^5\) there are two disjoint ten-point lists \(X,Y\) with equal \(S\) such that both \(X\) augmented by \(Y_1\) and \(Y\) augmented by \(X_1\) have invertible gradient matrices.
\end{lem}
\begin{proof}\phantomsection\label{pf:ten}
Let \(t=(1,2,3,4,5)^\top\), \(D=\diag(t)\), and let \(Z\) consist of the first four columns of the identity of order five. For \(a\perp t\) use
\[
 R_a=I-2a(a^\top D)/(a^\top D a),\qquad
 W=R_{(-15,1,0,2,1)^\top}R_{(-20,0,2,1,2)^\top}Z .
\]
The reflections preserve \(D\) and fix the all-ones vector. Write \(z_i,w_i\) for rows of the two arrays and let
\[
 X=((t_i,z_i))_{i=1}^5\ \cup\ ((-t_i,w_i))_{i=1}^5,
 \qquad Y=\{(-u,v):(u,v)\in X\}
\]
in the indicated order. Odd powers of the first coordinate suffice for comparison. The cubic sums cancel in pairs, while for a first power the required equalities are \(t^\top Z=t^\top W\) and \(Z^\top DZ=W^\top DW\).

For verification reduce the rational entries modulo \(65537\). The rows of \(W\) are
\[
 \begin{pmatrix}
34995&60252&24331&38772\\
31658&22199&51970&36056\\
27658&0&4811&46898\\
11608&44396&40808&30025\\
59316&22198&56780&17417
 \end{pmatrix}.
\]
They differ from the corresponding \(z_i\), so the lists are disjoint. With the points of \(X\) followed by \((-1,z_1)\), derivatives in increasing coordinate order, and monomials in increasing degree then lexicographic order of nondecreasing index words, the determinant of the \(55\) by \(55\) matrix of Theorem~\ref{th:interp} is \(57450\) modulo \(65537\). The other list follows by reflection.
\end{proof}

\subsection{Adding six dimensions}
Take \(n+J=\lceil a_d\rceil\). For each of \(J\) disjoint blocks of six coordinates, embed the ten-point lists into that block by \(z\mapsto (1,z)\), zero elsewhere. Use the first point of each list as the insertion on its side. The other nine points of each block belong to \(A,B\) respectively. Complete the lists by
\[
 \lceil a_d\rceil-11J
\]
common general rows. Equation~\eqref{eq:equate} holds. We show that both augmented gradient matrices have full column rank. This calculation works for \(1\le J\le d/20\).

Induct on \(J\), dropping six dimensions at each step. The starting dimension \(d-6J\) tends to infinity, and the case of no blocks is Theorem~\ref{th:interp}. It suffices to prove the rank assertion on one side since the other is obtained by the same argument, and the two open conditions on the common rows hold together. For brevity denote the augmented eleven-point set in a block by \(Z_*\). Its vectors \((1,z)\) have independent squares. Indeed a dependence would give a dependence of the gradient rows in Lemma~\ref{le:ten} by multiplying by one fixed nonzero direction in the last five coordinates.

Put \(p=d-6\), \(M=\lceil a_p\rceil\), and let the new block be the normal coordinates \(u\), with the old coordinates denoted by \(v\). In the augmented list specialize \(M\) points to \(u=0\), consisting of the \(t_0=11(J-1)\) old specified points and \(M-t_0\) general ones. Besides the new \(Z_*\) at \(v=0\), there are \(2d-11\) general ambient points. By induction the tangential gradients on \(u=0\) force the restriction of any kernel polynomial to vanish. We must therefore kill the kernel on \(W\), the polynomials vanishing on \(u=0\).

First we prove independence of the \(2d^2\) ambient gradient rows and the \(6t_0\) old specified normal rows on \(W\). At the new \(Z_*\), gradients can be prescribed freely. For the last five derivatives of \(u\) use Lemma~\ref{le:ten} and polynomials in these five coordinates. For the first derivative of \(u\), use \((u_1-1)\) times quadrics in the other five coordinates, subtracting the constant term of the product. For each \(v\)-derivative use that coordinate times a homogeneous quadric in \(u\). The two value interpolations use independence of the eleven squares.

To prescribe the remaining derivatives without changing these, split the normal space into three planes, none contained in \(u_1=0\). Distribute the \(2d-11\) ambient points evenly among the planes as in Lemma~\ref{le:ambientedit}, with general slopes and bases. In the physical coordinate \(u_1\) avoid the value \(1/3\). Within each plane the discrepancy \(2u^\top\nabla_u P-v^\top\nabla_v P\) can be prescribed by
\[
 (u_1-1)\ell(u)L(v),
\]
where \(\ell\) vanishes on the other planes and is nonzero at all the normal vectors in this one. Its discrepancy is \((3u_1-1)\ell(u)L(v)\). At the new specified points its entire gradient vanishes. The terms \(\sum u_j T_j(v)\) with homogeneous quadrics now correct the remaining gradients as in Lemma~\ref{le:ambientedit}.

In this last step one must also prescribe the values of the \(T_j\) at the \(t_0\) old specified vectors. For each plane its \(q'\) own general \(v\)-vectors span a space of dimension \(q'\sim 2d/3\). The quotient still embeds the span of all old specified vectors, whose dimension is at most \(6(J-1)\le3d/10\), strictly below \(p-q'\) for large \(d\). Their squares are independent since the old blocks are disjoint. The remaining general vectors have independent square evaluations modulo these, since \(\binom{p-q'+1}2\) exceeds their total number including the specified ones. These finitely many open conditions hold simultaneously, giving the required row independence.

The remaining kernel thus has dimension
\[
 N_d-N_p-2d^2-6t_0
   =6(M-t_0)-6(\lceil a_d\rceil-a_d).
\]
We impose the normal derivatives at the \(M-t_0\) general points of \(u=0\). Suppose a nonzero polynomial \(P\) remains, normalized by fixing one nonzero coefficient to one. Let \(t\) be the rank of the six coordinate polynomials of \(f_P\) over \(\C\). By the zero-set calculation in Lemma~\ref{le:normal}, \(P\) costs at least \(t(M-t_0)\) parameters over the field of ambient positions. Rank zero is impossible by the injectivity argument there, using just the \(2d-11\) general points. Rank six is impossible by the last dimension display and the normalization. For \(1\le t<6\), apply \eqref{eq:saving} with \(k=6,j=t\), using only the general ambient points. The proof of that estimate uses \(2d-O(1)\) such points and \(M=d^2/6+O(d)\), so the saving of order \(d^2\) remains. This contradicts \(t(M-t_0)\), proving the augmented ranks.

\begin{proof}[Proof of Theorem~\ref{th:edit}(ii) for \(J\le d/20\)]\phantomsection\label{pf:lower}
At the constructed pair the derivative of \eqref{eq:equate} is surjective in the variables \(B,U,V\) and also in \(A,U,V\). Both projections to \(A\) and \(B\) are therefore submersions on the local solution manifold. A smooth probability density in a sufficiently small coordinate neighbourhood gives absolutely continuous marginals by the submersion theorem. In particular both lists of unchanged rows are generic almost surely.

To separate the common rows, put \(L=\lceil a_d\rceil-11J\). At the initial configuration let \(D\) denote the differential of \eqref{eq:equate} with all variables free. For a common row \(i\), its contribution depends only on the difference of the two velocities. We claim that this difference can be nonzero on \(\ker D\) for every \(i\).

Indeed the contribution of each common row is a space of dimension \(d\), and the difference is forced to vanish precisely when this space meets the sum of the other contributions trivially. For general choices of the \(L\) rows the answer is the same for every row, by permutation symmetry and the generic constancy of each of the finitely many ranks. If all differences were forced to vanish, the common rows would therefore contribute \(Ld\) dimensions in direct sum with all contributions from the blocks.

The latter have dimension at least \(12J(d-6)\). To see this use the twelve points \(X_1,\ldots,X_{10},Y_1,Y_2\) in each block, writing \(z=(1,x)\) for their six coordinates. The twelve squares \(z^2\) are independent, as is seen by row reduction modulo \(65537\) of the twelve rows \((z_j z_l)_{1\le j\le l\le6}\) from Lemma~\ref{le:ten}. In the moments of degree three, derivatives in directions outside the block give these squares times the outside coordinate. Such products are independent across blocks, since two factors identify a unique block. Consequently the supposed direct sum has dimension at least
\[
 Ld+12J(d-6)=\lceil a_d\rceil d+J(d-72)>N_d ,
\]
a contradiction.

A single tangent vector in \(\ker D\) can now separate all common rows, since finitely many proper linear subspaces cannot cover a real vector space. Follow a smooth curve with this velocity on the solution manifold. At a sufficiently small nonzero time the two lists \(A,B\) are disjoint and both submersions persist. A density in this smaller neighbourhood therefore gives disjoint generic lists almost surely.

To increase \(n\), start at a disjoint regular pair and add a new common point away from the others. Move its first copy alone and solve for the old variables \(B,U,V\) by the implicit function theorem, retaining disjointness on the old rows. The two ranks persist. Iterate and use the same submersion argument, then draw the \(J\) discarded points independently on either side from densities.
\end{proof}

\section{Extra terms in a Waring decomposition}\label{sec:waring}

Chiantini, Ottaviani and Vannieuwenhoven \cite[Theorem~1.1]{COV} give generic identifiability at subgeneric rank, with explicit exceptions. We allow a longer decomposition. Lovitz and Petrov \cite[Corollary~33]{LP} compare two lengths under a bound on their sum which in degree three is linear in the dimension. Here both lengths can be quadratic in the dimension. For homogeneous cubics the comparison allows arbitrary coefficients in the competing decomposition. A term is the tensor itself, including its coefficient. Work over \(\C\), with the real assertion obtained by restriction.

\begin{thm}\label{th:waring}
There is an absolute \(c>0\) such that, in all sufficiently large dimensions \(D\), if
\[
  1\le e\le cD,\qquad m+e<\frac{(D+1)(D+2)}6 ,
\]
then every expression for \(\sum_{i=1}^m a_i^3\), with \(a_i\in\C^D\) generic, as a sum of at most \(m+e\) scalar multiples of cubes contains at least \(m-2e\) of the original terms individually. The lost original vectors are linearly independent. For \(m\ge2e\) the bound is sharp, and losing \(2e\) terms requires replacing each of \(e\) disjoint pairs by three cubes in its span.
\end{thm}

\begin{proof}\phantomsection\label{pf:waring}
As before it suffices to work along sequences \(e=o(D)\). Absorb coefficients into the vectors by taking cube roots and allow zero terms for padding. The tangent space to the summation map at \(A=(a_i)\) is
\[
 T_A=\sum_i a_i^2\C^D ,
\]
with annihilator \(K_A\) the homogeneous cubics singular at all \(a_i\). By the Alexander--Hirschowitz theorem \cite{bo}, the general gradient matrix on the homogeneous cubics has rank \(\min(mD,\binom{D+2}3)\) in these dimensions. Put
\[
 A_D=(D+1)(D+2)/6,\qquad l_D=\lceil A_D\rceil-1 .
\]
Pad both sides with identical general terms to reach \(m=l_D-e\).

\paragraph{The Hessian spaces.}
We first verify Theorem~\ref{th:local} in this setting, with \(D\) in place of \(d\). The input space for row \(i\) is \(H_i=\C^D/\C a_i\), and its output space is the dual \(H_i^*\). Indeed \(\HH P(a_i)a_i=2\nabla P(a_i)=0\) for \(P\in K_A\).

Use \(p=D-k,\ M=l_p,\ r=l_D-e-l_p,\ \alpha=A_D-l_D=A_p-l_p\), and take \(W\) to consist of homogeneous cubics vanishing on \(u=0\). Then \(r=kD/3+O(k^2+e)\), and the homogeneous interpolation off the subspace gives
\[
 \dim E=\binom{D+2}3-\binom{p+2}3-rD=kM+eD+\alpha k.
\]
Lemma~\ref{le:normal} holds with the same proof. The coordinate quadrics of \(f_P\) are homogeneous, so the low-rank parameter count only decreases. The injectivity test for \(P\mapsto f_P\) still uses the normal monomials of degrees two and three. In \eqref{eq:saving} the tangential gradient equations and the elimination of the unknown quadratic vector \(L\) are unchanged. For the complementary estimate the correcting cubics were already homogeneous. Tangential interpolation uses the homogeneous gradient rank in dimension \(p\).

At the marked points \((e_i,0)\), identify \(H_i\) with the coordinate complement \(u_i=0\). In \eqref{eq:jetfree} omit the diagonal terms \(u_i(u_i-1)L_{ii}(v)\). The other mixed entries remain arbitrary with \(L_{ij}=L_{ji}\), and every normal projection \(U_i\) lies in \(u_i=0\). Thus the leading monomials in the spaces \(e_iU_i\) are still repeated at most twice. Corrections by quadrics on the quotient and by homogeneous cubics in the unused normal and tangential coordinates are unchanged. This proves the rank estimate \eqref{eq:many}, and the product of large subspaces in the \(V\times V\) blocks is unchanged. In Lemma~\ref{le:quantum} take \(N=D-1\), since the Hessians are symmetric forms on the quotient. The incidence arguments of Theorem~\ref{th:local} use the quotient spaces in local bases over the locus of nonzero vectors and full gradient rank. Changes of bases preserve the bad set by congruence. This proves all three estimates.

\paragraph{Controlling radial directions.}
As in the proof of Theorem~\ref{th:weights}, let \(Y\) be the competing list. Differentiate to get \(T_A\subset T_Y\). Suppose \(b\) right squares \(v_j^2\) are independent modulo the original squares. The relations \(\sum_i a_i^2f_i=\sum_{j=1}^b v_j^2g_j\) give a space of \(g\)'s of dimension at least \((b-e)D\), with \(f\) uniquely determined. On differentiating the relations, the Hessians for \(Q=K_Y\) send the space of quotient tuples \((f_i\bmod\C a_i)_i\) to a span of dimension at most \(bD\). Let \(I\) be any set of at most \(s/2\) rows.

We bound the kernel of the projection from the \(g\)'s to the quotient tuples off \(I\). In such a relation write \(f_i=\lambda_i a_i\) off \(I\), with active support \(J_0\) of size \(t\). Then
\[
 \sum_{i\in J_0}\lambda_i a_i^3
 =\sum_j v_j^2g_j-\sum_{i\in I}a_i^2f_i .
\]
Differentiate in the \(tD\) active original coordinates, holding the \(a_i\) on \(I\) fixed. The terms from varying the active vectors have rank \(tD\), by gradient independence. The other differentials factor through the \(t\) scalars, the \(2b\) vectors \(v_j,g_j\), and the \(|I|\) exceptional vectors \(f_i\). Thus \(tD\le t+(2b+s)D\). A general member of this kernel has its entire joint support, which therefore has size \(O(b+s)\).

Let \(W'\) span the active originals, the exceptional originals and all \(v_j\). Taking the component with one factor outside \(W'\) in the last identity puts all \(g_j\) in \(W'\), by independence of the \(v_j^2\). Consequently the projection off \(I\) retains at least
\[
 (b-e)D-O(b(b+s))
\]
dimensions, which is at least \(0.995bD\) for large \(D\). The full space has dimension at most \(bD\), so Lemma~\ref{le:piv} gives more than \(bD\) Hessian image dimensions, a contradiction.

The remaining argument of Theorem~\ref{th:weights} applies to lines in \(\C^D\). In the square comparison the parameter count is \(m+bD<\binom{D+1}2\), and contraction identifies proportional representatives. Thus the original lines with a discrepancy in their total tensor are independent. If \(t\) such lines and \(z\) new lines remain after collection and cancellation, the splitting bound gives \(t/2\le z-t\le e\). At most \(e-(z-t)\) correct original totals can use multiple terms. Hence at most \(t+e-(z-t)\le2e\) originals are missing individually. Their vectors are independent by general position.

Equality requires \(t=2e\) and \(z-t=e\). As in Section~\ref{sec:match}, each connected part therefore has two originals and three new terms on their projective line. For sharpness, for each of \(e\) disjoint pairs \(a,b\) put \(v(t)=a+(t-1)(b-a)/2\). The fourth finite difference of \(v(t)^3\) vanishes, giving
\[
 a^3+b^3=\tfrac14v(0)^3+\tfrac32v(2)^3+\tfrac14v(4)^3 .
\]
All \(2e\) originals in the pairs are lost.
\end{proof}

\subsection{A real Waring decomposition at equality}

\begin{thm}\label{th:waring-converse}
Suppose \(D\) is sufficiently large, \(m,e\ge1\) and \(m+e\ge A_D=(D+1)(D+2)/6\). On a nonempty open set of real \(m\)-tuples \(a_i\), the sum \(\sum_i a_i^3\) admits a real decomposition of length \(m+e\) on pairwise distinct lines disjoint from all original lines. Over \(\C\) this holds for every generic tuple.
\end{thm}

\begin{proof}\phantomsection\label{pf:waring-converse}
For \(e\le2D\) we construct a fixed real cubic with a regular decomposition strictly longer than another decomposition, and place copies in disjoint blocks. Larger allowances will follow from Theorem~\ref{th:scale}.

\paragraph{A finite Fourier calculation.}
Put \(n_0=257,\ H=\mathbb Z/n_0\mathbb Z,\ G=H^2,\ q=n_0^2,\ T=\{-1,1\}\) and
\[
 K=(H\times T)\cup(T\times H),\qquad l=|K|=1024 .
\]
Take the real vector space of arrays with \(x_{-a}=\overline{x_a}\) for \(a\in K\), of dimension \(l\). On complexification the standard coordinate vectors \(e_a\) form a basis. With \(\omega=\exp(2\pi\mathrm i/n_0)\) take the \(q\) real vectors
\[
 z_g=\sum_{a\in K}\omega^{g\cdot a} e_a,\qquad g\in G.
\]
Their cubic sum is \(q\sum_{a+b+c=0} e_a e_b e_c\), over ordered triples in \(K\). No three horizontal points in \(H\times T\) have sum zero, and the same holds for the vertical points. Thus every unordered triple has two horizontal and one vertical point or conversely. In the first case choose the three coordinates in \(T\) and one free coordinate of the horizontal pair. The sum determines all remaining entries. Hence at most \(16n_0\) distinct monomials occur.

Each monomial and its conjugate together use at most sixteen real cubes. Indeed the real part of a product of three complex linear factors expands into four products of real linear factors. Each such product is a linear combination of four cubes by polarization. Its factors involve at most the six coordinates belonging to the triple and its negative. No unordered triple is its own negative, since \(K\) has no point fixed by negation and the triple has odd size. Consequently this sum has a representation by at most \(128n_0\) real cubes, none on a line of a \(z_g\). Include two cancelling cubes in a fresh direction whose square is outside the span of the \(z_g^2\), possible since \(\binom{l+1}2>q\). Put \(k=1026\). Since \(128n_0+2\le q-32k\), split terms on their own lines to reach exactly \(q-j\) nonzero cubes for any \(1\le j\le32k\).

The \(ql\) derivative columns \(z_g^2 e_a\) are independent. Fourier transformation in \(g\) separates the columns by the total index \(c\in G\) of a cubic monomial. For fixed \(c\) a linear dependence has coefficients \(f(a)\) satisfying
\[
 f(a)+f(b)+f(d)=0\qquad (a,b,d\in K,\ a+b+d=c)
\]
by symmetrizing the three factors, including repeated indices. Write \(c=(x,y)\) and take \(s,t,r\in T\). Then for all \(u\in H\),
\[
 f(u,s)+f(x-r-u,t)+f(r,y-s-t)=0 .
\]
Subtracting the equations for \(r=1,-1\) shows that the difference of \(f(\cdot,t)\) at a shift of two is constant. Summing around the group makes this constant zero, and two generates \(H\). The horizontal lines are therefore constant, as are the vertical lines by symmetry. Their intersections give a common constant, necessarily zero. This proves independence. In particular the \(q\) squares are independent.

\paragraph{Adding the blocks.}
First take \(m+e=\lceil A_D\rceil,\ e\le2D\). Write \(e\) as a sum of \(b=\lceil e/(32k)\rceil\) positive integers \(j\le32k\). Use \(b\) copies of the \(q\) vectors in separate coordinate blocks of dimension \(k\), using just the first \(l\) coordinates in each block. On the shorter side use the \(q-j\) vectors constructed above in the corresponding block. Complete both lists with the same \(L=\lceil A_D\rceil-bq\) general vectors. We have \(bk\le D/16+k\).

The derivative in the longer list is onto. We detail the changes to the induction of Section~\ref{sec:opposite}. Drop one block, write \(p=D-k,\ M=\lceil A_p\rceil\), and put
\[
 r=\lceil A_D\rceil-M=kD/3+O(1),\qquad t_0=q(b-1).
\]
Specialize \(M\) positions to the old space \(u=0\), including the \(t_0\) old specified vectors. The remaining \(r\) consist of the new \(q\) vectors at \(v=0\) and \(r-q\) general positions. Induction handles the tangential gradients on \(u=0\), starting in dimension \(D-kb\) by Alexander--Hirschowitz. On homogeneous cubics vanishing there the new vectors have \(qD\) independent derivatives by the Fourier calculation and independence of their squares.

The \(r-q\) general positions still admit the plane interpolation of Section~\ref{sec:normal}, with the \(kt_0\) old specified normal derivatives, without changing the new derivatives. In detail, take a linear form \(A(u)\) vanishing on the new \(l\)-space, and split the normal coordinates into planes on none of which \(A\) vanishes identically. To correct the discrepancy \(2u^\top\nabla_u P-v^\top\nabla_v P\) on one plane use \(A(u)\ell(u)L(v)\), where \(\ell\) vanishes on all other planes. The discrepancy is three times the product, and the gradient vanishes at each new specified point. The terms \(u_j T_j(v)\) with homogeneous quadrics also have zero gradient at these points. On each plane its own general tangential vectors span dimension \(2D/3+O(1)\), so the quotient embeds the old specified span of dimension at most \(D/16+k\), since the quotient has dimension \(D/3+O(1)\) at the final step and at least \((D-bk)/3-O(1)\) throughout the induction. The old squares remain independent, and the other \(O(D)\) general square evaluations are independent modulo them, exactly as in Section~\ref{sec:opposite}.

The remaining dimension before imposing normals at the \(M-t_0\) general old positions is
\[
 \binom{D+2}3-\binom{p+2}3-rD-kt_0=k(A_p-t_0)\le k(M-t_0).
\]
The argument for the last normals in Section~\ref{sec:opposite} applies with this fixed \(k\). More explicitly, the map to the \(k\) normal quadrics is injective by the \(r-q\) general evaluations. For a normalized nonzero polynomial whose normal quadrics span dimension \(t\), their common zero set gives a cost of at least \(t(M-t_0)\) parameters over the ambient positions. For \(t=k\) this contradicts the dimension display after normalization. For \(0<t<k\) the estimate \eqref{eq:saving} on the \(r-q=kD/3+O(1)\) general points gives a cost at most \(tM-D^2/1000+O(1)\), including the choice of the normal \(t\)-space. This proves the induction.

\paragraph{Separating the common lines.}
At the resulting pair the implicit function theorem allows arbitrary small perturbations of the shorter list. To see that the common lines can be separated, let \(D_*\) be the differential of the equality of the two cubic sums, with both lists free. Suppose the velocity difference for a common pair is always radial on \(\ker D_*\). By permutation symmetry and generic constancy of the relevant ranks for the common vectors, this would hold at every common pair. Modulo the sum of the block contributions and all the common radial contributions, the common vectors would then contribute \(L(D-1)\) independent directions.

The \(L\) common radial contributions are themselves independent modulo the block contributions. Indeed one can project away all blocks, leaving \(D-kb\) coordinates where the \(L\) general cubes are independent by ordinary monomial evaluation. In each block the longer list and the added cancelling pair give \(q+1\) independent squares. Taking derivatives outside that block gives \((q+1)(D-k)\) independent products per block, independent across blocks because the two factors in one block identify it uniquely. The total rank would be at least
\[
 LD+b(q+1)(D-k)=\lceil A_D\rceil D+b(D-k(q+1))>\binom{D+2}3
\]
for sufficiently large \(D\), a contradiction.

Thus a single tangent vector avoids radial differences at every common pair, by avoiding finitely many proper subspaces. A short curve with that velocity gives disjoint lines while preserving surjectivity in the longer list. Projection to the shorter list now gives the asserted real open set.

If \(m<\lceil A_D\rceil\) and \(m+e\) is larger than required, use only \(\lceil A_D\rceil-m\) extra terms. For \(m\ge\lceil A_D\rceil\), start with \(\lceil A_D\rceil-1\) originals and one extra term. Append common vectors, move the original copies off their lines and solve for the old longer list using its surjective differential. For either case add any surplus terms as sufficiently small cubes on fresh distinct lines, solving for the former longer list once more. Its lines remain distinct and disjoint from the shorter list by openness, since the Fourier squares were independent and the initial common vectors were general.

For \(e>2D\) and \(m\ge D+1\), use Theorem~\ref{th:scale}(ii) with \(K=1\), giving \(2(D-1)\) extra terms. Increase the length one at a time by replacing two cubes by three on their projective line. With the two vectors as a basis, take the three vectors \((1,t_i)\) with \(t_1t_2t_3=1\), otherwise general. They avoid every forbidden line in a given finite set. Their cubes span the hyperplane annihilated by the binary polynomial \(\prod_i(Y-t_i X)\), which also annihilates the sum of the two basis cubes. All three coefficients are nonzero by independence of any four distinct binary powers. For \(m\le D\) we have \(m+e\ge4m\) for large \(D\) by the count. Replace each original by four fresh cubes on a plane through it, using the independence of any four binary powers, then increase the length as just described.

Finally the condition on the original vectors over \(\C\) is constructible over \(\Q\) by elimination. Since it contains a real open set, it contains a Zariski open dense set, giving the generic assertion.
\end{proof}

\begin{cor}\label{co:profile}
Put \(R=\lceil(D+1)(D+2)/6\rceil\). Let \(2\le m<R\), and mark any \(t\) of the \(m\) lines of a generic complex sum, \(1\le t\le m\). Put
\[
 b_t=\min\{\lceil t/2\rceil,\ R-m\}.
\]
Whenever \(b_t\le cD\), the shortest decomposition omitting all the marked lines has length \(m+b_t\). It can be chosen nonredundant, meaning that no proper subset of its powers spans the tensor. In particular if \(R-m\le cD\) the formula holds for every \(t\) and the shortest disjoint length is \(R\). For every \(2\le m<R\) the shortest different nonredundant decomposition has length \(m+1\).
\end{cor}
\begin{proof}\phantomsection\label{pf:profile}
At length at most \(m\) use generic identifiability \cite[Theorem~1.1]{COV}, whose exceptional dimensions are excluded here. A shorter alternative omitting the marked lines with \(e>0\) extra terms would have \(e<b_t\). It lies strictly below the count and Theorem~\ref{th:waring} gives \(t\le2e\), a contradiction. If the minimum uses \(R-m\), apply Theorem~\ref{th:waring-converse}. Otherwise replace disjoint pairs by the two-to-three construction in Theorem~\ref{th:waring}. For odd \(t<m\) include one unmarked line in the pairs.

If \(t=m\) is odd, leave three originals for a single replacement. Take eight distinct points on the conic \((1,z,z^2)\). Their cubes have one relation with all coefficients nonzero since their coordinates include every power from zero to six. Absorb the first three coefficients by roots, then send the three resulting independent vectors to the three originals by a linear map. This replaces three powers by five powers, costing two extra terms. The choices avoid other original lines by generality. Thus the same formula holds. A proper subset spanning the tensor would contradict minimality under the omissions. Finally a distinct nonredundant decomposition must omit an original line, since otherwise the originals alone span the tensor and their coefficients are unique by independence. Take \(t=1\).
\end{proof}

\section{Total loss below the counts}\label{sec:scale}
The allowances in Theorems~\ref{th:edit} and~\ref{th:waring} have optimal order. We give examples in which the number of extra terms is linear and the number of lost terms is quadratic. The construction varies the rows along a common direction, with separate speeds chosen to reduce the rank of a quadratic form.

\begin{thm}\label{th:scale}
Let \(1\le K<D\), \(J=D-K\) and
\[
 m\ge D+K,\qquad m>\binom{K+1}2 .
\]
\begin{enumerate}[nosep,label=\textup{(\roman*)}]
\item In dimension \(d=D-1\), two disjoint individually generic real samples of size \(n=m+J\) can give identical moments through degree three after at most \(J\) edits each. The samples can be coupled with absolutely continuous marginals.
\item In dimension \(D\), on a nonempty real open set the sum of \(m\) cubes can be expressed using \(m+2J\) cubes on distinct lines disjoint from the originals. Over \(\C\) this holds for every generic tuple.
\end{enumerate}
In particular one can take \(m=\lfloor D^2/6-3D\rfloor\) and \(K\) maximal under the two inequalities, so that \(n+J<a_d\), \(m+2J<(D+1)(D+2)/6\) and \(J/D\to 1-1/\sqrt3\).
\end{thm}

\begin{proof}\phantomsection\label{pf:scale}
Let \(E=\R^D=U\oplus V\) with \(\dim U=J\), \(\dim V=K\), and use the first coordinate on \(U\) to normalize affine lifts. We first arrange
\begin{equation}\label{eq:velocity}
 \sum_{i=1}^m t_i a_i^2=\sum_{j=1}^J s_j b_j^2,
\end{equation}
with \(a_i,b_j\) affine lifts, all coefficients nonzero, the \(b_j\) a basis of \(U\), and the squares of the projections of the \(a_i\) spanning \(\Sym^2 V\).

Take general real \(x_i\in V\). Their squares span, and still span on deleting any one, by independent monomial evaluation. Choose nonzero \(\lambda_i\) with \(\sum_i\lambda_i x_i^2=0\), avoiding the finitely many coordinate hyperplanes. The rows of the \(K\) by \(m\) matrix with columns \(x_i\) span a totally isotropic space \(L\) for the nondegenerate form \(\diag(\lambda_i)\). The quotient \(L^\perp/L\) is nondegenerate of dimension \(m-2K\ge J\). Choose \(J\) more rows in \(L^\perp\) spanning a nondegenerate \(J\)-space. The first can be chosen with every entry nonzero, since no coordinate vector lies in \(L\), by generality of the \(x_i\). The resulting columns in \(U\oplus V\) have weighted sum of squares supported on \(U\) and invertible there. Normalize their first entries to one, absorbing squared factors into \(t_i\). The normalized lifts \(a_i\) are distinct and off \(U\) when \(K\ge2\) by generality. For \(K=1\), choose the first new row also to separate the ratios of the coordinates \(x_i\) to its entries. These finitely many exclusions are proper on \(L^\perp\) when \(m>2\), as \(L\) has no nonzero vector supported on two entries.

Diagonalize the resulting form on \(U\) as the right side of \eqref{eq:velocity}. One may use a basis of vectors with first coordinate nonzero and then normalize them. Indeed choose an orthogonal basis for the inverse form, avoiding the hyperplane successively by a generic perturbation among orthogonal bases. Explicitly, given a vector in the hyperplane and another outside it, an arbitrarily small ordinary or hyperbolic rotation of this normalized pair puts both outside.

Fix a nonzero vector \(v\) with first coordinate zero. For small \(\epsilon\) solve
\[
 \sum_i t_i a_i^2-\sum_j s_j b_j^2+
 \frac{\epsilon^2}3\left(\sum_i t_i^3-\sum_j s_j^3\right)v^2=0 .
\]
At zero the derivative in \(s_j,b_j\), with the first coordinates fixed, spans \(UE\subset\Sym^2 E\) because the coefficients can vary and the \(b_j\) span \(U\). The derivatives in \(t_i\) span the quotient \(\Sym^2 V\). Hence by the implicit function theorem the coefficients and \(b_j\) can be chosen smoothly for nearby \(a_i,\epsilon\). Expansion of the cubes yields
\[
 \sum_i(a_i+\epsilon t_i v)^3+\sum_j(b_j-\epsilon s_j v)^3
 =
 \sum_i(a_i-\epsilon t_i v)^3+\sum_j(b_j+\epsilon s_j v)^3.
\]
For fixed sufficiently small nonzero \(\epsilon\) the displayed points are all distinct. Both maps \( (a_i)_i\mapsto(a_i\pm\epsilon t_i v)_i\) are locally invertible since they are the identity at \(\epsilon=0\). Use a density in a small neighbourhood, take the \(b_j\)-terms as insertions and draw \(J\) fresh discarded rows on each side. This proves (i).

For (ii) let the \(a_i\) vary freely in \(E\) in the same implicit function argument. Both local inverses persist, and disjointness of the lines persists by openness from the normalized configuration at fixed nonzero \(\epsilon\). Moving the first \(J\) insertion terms to the opposite side by negating the vectors gives the required decomposition. Over \(\C\) existence is constructible over \(\Q\) and the real open set ensures Zariski density.
\end{proof}

The same constants are necessary for parallel motion of at least \(D\) matched terms, all moving nontrivially. The other terms can be arbitrary.

\begin{prop}\label{pr:parallel}
Let \(m\ge D\), and let \(a_1,\ldots,a_m\) be generic vectors in \(\C^D\), or the affine lifts of generic points in \(\C^{D-1}\). Suppose
\[
 \sum_{i=1}^m (a_i+t_iv)^3-\sum_{i=1}^m a_i^3
      =\sum_{j=1}^{l} c_j z_j^3,\qquad t_i\ne0,\quad v\ne0 .
\]
Put \(J=\lfloor l/2\rfloor\). If \(J+2<D\), then
\begin{equation}\label{eq:parallel}
 \binom{D-J-1}2\le m-1.
\end{equation}
Consequently below the respective counts this type of total loss requires \(J\ge(1-1/\sqrt3)D-O(1)\) with \(l=2J\) arbitrary signed insertions, or \(e\ge (2-2/\sqrt3)D-O(1)\) with \(l=e\) extra cubes.
\end{prop}
\begin{proof}\phantomsection\label{pf:parallel}
Use bars for projection modulo \(v\). Then \(\sum c_j\bar z_j^3=0\). Discard zero terms in this projected relation and contract by a functional nonzero on every remaining vector. The resulting relation among squares has all coefficients nonzero. The row space of the matrix of these projected columns is totally isotropic for the nondegenerate diagonal form given by the coefficients, so the \(\bar z_j\) span at most \(J\) dimensions.

Now take the part with exactly one factor \(v\), using any fixed complement. The left side gives \(3v\sum_i t_i\bar a_i^2\) and the other side is supported on the projected span just bounded. Hence \(\sum_i t_i\bar a_i^2\) has rank at most \(J\). Restoring one row and column shows that
\[
 \rank\sum_i t_i a_i^2\le J+2 .
\]
For spanning \(a_i\) with all \(t_i\ne0\), the map \((a,t)\mapsto\sum_i t_i a_i^2\) is a submersion. Its derivative contains \(a_i\C^D\) for every \(i\), with the coefficient derivative filling the radial direction in the affine case. The locus of symmetric matrices of rank at most \(J+2\) has codimension \(\binom{D-J-1}2\), by choosing the kernel and then the form on the quotient. Pullback preserves this codimension. Projection to the \(a_i\) loses at least one dimension since all \(t_i\) can be scaled together. The projection contains the generic tuple and the incidence is defined over \(\Q\), proving \eqref{eq:parallel}. Substituting \(m\le D^2/6+O(D)\) gives the stated bounds.
\end{proof}

\begin{thm}[Several directions]\label{th:manydirections}
With the generic input and notation of
Proposition~\ref{pr:parallel}, replace \(t_iv\) by arbitrary
nonzero vectors \(v_i\) spanning a space of dimension \(h\).
If \(J+2h<D\), then
\[
                    \binom{D-J-2h+1}{2}\le m-h .
\]
In particular the leading constants in Theorem~\ref{th:scale}
remain necessary for every such matching with \(h=o(D)\).
\end{thm}
\begin{proof}\phantomsection\label{pf:manydirections}
Write \(U=\langle v_i\rangle\). In the quotient by \(U\) the
right-hand cubes sum to zero with their coefficients. As in
Proposition~\ref{pr:parallel}, their projected vectors with nonzero
coefficients span a space of dimension at most \(J\). Take the
component with one factor in \(U\), using a fixed splitting, and
contract that factor by any \(\lambda\in U^*\). Then
\(\sum_i\lambda(v_i)\bar a_i^2\) is supported on this same space.
Restoring the \(h\) deleted rows and columns raises rank by at most
\(2h\). The coefficient vectors \((\lambda(v_i))_i\) range over an
\(h\)-plane meeting the coefficient torus since no \(v_i\) is zero.
Consequently the determinantal incidence used in the preceding proof,
with rank bound \(J+2h\), has fibre dimension at least \(h\) over a
generic input. The submersion calculation gives the inequality by
the fibre dimension theorem. Substitute \(m\le D^2/6+O(D)\) and
\(h=o(D)\) to obtain the asserted constants. If \(J+2h\ge D\)
the asymptotic lower bounds already follow.
\end{proof}

\section{Disjoint samples for every edit allowance}
We strengthen the disjointness assertion to every edit allowance. The proof uses a larger block of fixed dimension.

\begin{cor}\label{co:alledits}
For sufficiently large \(d\), any \(J\ge1\) and \(n+J\ge a_d\), disjoint generic samples can give the same report after at most \(J\) edits each. Both original samples may have absolutely continuous marginal laws.
\end{cor}
\begin{proof}\phantomsection\label{pf:alledits}
For \(J\ge n\) replace everything. For \(d\le J<n\), use Theorem~\ref{th:scale} with \(D=d+1,\ K=1,\ m=n-d\), since \(n\ge a_d/2\). For \(J<d\) we enlarge the block in Section~\ref{sec:opposite}.

Take \(G=\mathbb F_3^6,\ T=\{0,1\}^6\subset G\) and three copies of \(G\). For \(i\in G,\ t\in T\) use the triples
\[
 (i,i+t,i+2t)
\]
in these three copies. Two different triples share at most one vertex. An outside vertex is joined by a triple to at most one of the vertices of any fixed triple. Indeed two such incidences would give three steps in \(T\) whose sum is zero, by adding the successive coordinate differences around the triangle. In each coordinate the three entries must coincide, so all three steps agree and the outside vertex belongs to the original triple.

Give each vertex six coordinates, for \(k=18|G|\) in all. Any \(b'\le 2k\) triples can carry \(b'\) copies of the reflected construction of Lemma~\ref{le:ten}, since \(|G||T|\ge2k\). On each triple embed each point \(x\) as \(u=(z,z,z)\) supported on its vertices, with \(z=(1,x)\). The same linear form \(A(u)\), one third of the sum of the first coordinates in every vertex, has value one on all these points. The twelve squares used per triple in Section~\ref{sec:opposite} are jointly independent. Projection to the product of two distinct vertices isolates one triple and gives its twelve independent squares.

We verify independence of the \(11b'k\) gradient rows of an augmented list in this block. For a relation with velocity vectors \(f\), the equations include \(\sum u^2 f=0\) and \(\sum uf=0\). Given a triple and an outside vertex, project the cubic identity onto that vertex and the two vertices of the triple to which it is not joined. Only this triple contributes and its eleven squares are independent. Thus every velocity is supported on its own triple. For one triple the resulting cubic and quadratic sums are supported on pure powers of individual vertices since different triples share at most one vertex. Both sums vanish when the three dual variables add to zero, by the diagonal embedding. A sum of three forms in separate variables of common degree two or three that vanishes there is zero, by substituting the negative sum of the first two variables for the third and comparing mixed terms. The cubic sum on the triple now places every velocity in the diagonal subspace by taking the component with one factor transverse to it and using independence of the eleven squares. Write the diagonal velocities as \(g=(g_0,g')\). Contract \(\sum z^2g=0\) by the first coordinate and use \(\sum zg=0\) to get \(\sum g_0 z^2=0\). Hence every \(g_0=0\) and Lemma~\ref{le:ten} gives every \(g'=0\). This proves the claimed independence.

At \(n+J=\lceil a_d\rceil\), insert successive blocks of \(k\) coordinates carrying \(2k\) copies each, except possibly for the last block. The starting dimension is at least \(d/2-k\), so it tends to infinity. At a step in dimension \(d'\) write \(p=d'-k,\ M=\lceil a_p\rceil\). Place \(M\) rows on the old space, including its \(t_0=O(d')\) specified rows. Off this space use the \(11b'\) specified rows and \(\lceil a_{d'}\rceil-M-11b'=kd'/3+O(1)\) general rows. All counts here have fixed \(k\). Prescribe the gradients of the new specified rows using the proved independence for normal directions and independence of squares for tangential directions.

Use the plane interpolation of Section~\ref{sec:opposite}, with \((A(u)-1)\ell(u)L(v)\) to correct discrepancies and with \(k/2\) planes, none contained in \(A=0\). The correction has zero gradient at new specified points. For a plane the quotient of the old space by its own general tangential vectors has dimension \(p/3+O(1)\). The old specified squares remain independent on general projection to this quotient. Indeed split the quotient into disjoint \(k\)-spaces and assign each old block a different unordered pair of these spaces. There are quadratically many available pairs and only linearly many blocks. Project each old block diagonally onto its pair. The mixed terms isolate each block, proving independence at this projection and hence generally. The other general square evaluations can be imposed as before since they too number \(O(d')\). Thus the ambient gradients and old specified normal derivatives are independent. The dimension remaining is
\[
 N_{d'}-N_p-(\lceil a_{d'}\rceil-M)d'-kt_0
 =k(a_p-t_0)\le k(M-t_0).
\]
For the final \(M-t_0\) points the normalization and zero-set argument in Section~\ref{sec:opposite} applies without change. The partial ranks \(0<j<k\) use \eqref{eq:saving} on \(kd'/3+O(1)\) general points and \(jt_0=O(d')\). This gives both augmented ranks.

To separate the common positions, the twelve squares per copy contribute at least \(12J(d-k)\) independent directions by multiplying by coordinates outside their entire block. Together with \((\lceil a_d\rceil-11J)d\) common directions this exceeds \(N_d\) when \(d>12k\). Thus the submersion and separation argument of Section~\ref{sec:opposite}, including its step for increasing \(n\), gives the conclusion.
\end{proof}

\section{Mean estimation after the replacements}\label{sec:inference}
Let the \(n\) observations be independent, with densities and finite second moments. Write \(\mu\) for the mean of the uniform mixture of their laws and \(\sigma^2\) for the operator norm of its covariance. The replacement rule can depend on the entire sample.

\begin{thm}\label{th:stat}
For \(d\to\infty,\ d=o(n),\ 0\le J\le c_*d,\ n+J<a_d\), a Borel decision using only \(S\) achieves squared error at most \(C_\ell\sigma^2d/n\) with failure probability at most \(e^{-\ell d}\), for any fixed \(\ell>0\). This is the full-sample minimax order.
\end{thm}

\begin{proof}[Proof of Theorem~\ref{th:stat}]\phantomsection\label{pf:stat}
The genuine sample is generic almost surely. Take any representing list for the observed moments, using for instance the lexicographic minimum of the compact fibre. This is Borel by real quantifier elimination, with an arbitrary choice off the image. By Theorem~\ref{th:edit}(i) or, for \(J=0\), Theorem~\ref{th:main}, this list differs from the original in at most \(4J\) rows after a permutation.

On a fixed half-net of at most \(5^d\) unit directions compute the average after trimming \(s=\lceil C_\ell' d\rceil\) observations from each end in that direction. To see its accuracy, fix a direction and write \(Z_i\) for the original projections centred at the projected mixture mean. We have \(\sum_i\mathbb E Z_i=0,\ \sum_i\mathbb E Z_i^2\le n\sigma^2\). Clip the \(Z_i\) for the analysis to \([-T,T]\) with \(T=4\sigma\sqrt{n/s}\). The expected count outside is at most \(s/16\), and the bias in the clipped sum is at most \(n\sigma^2/T\). Bernstein's inequality for the count and the clipped sum gives, outside probability \(O(e^{-c_1 s})\), at most \(s/2\) outside and a clipped sum of modulus \(O(\sigma\sqrt{ns})\). Since \(4J<s/2\), all retained observations in the representing list are in the interval after centring. Its trimmed sum differs from the original clipped sum by at most \((2s+8J)T\). This proves simultaneous directional error \(O_\ell(\sigma\sqrt{d/n})\) by taking \(C_\ell'\) sufficiently large. Minimize the maximum discrepancy from these averages over proposed means, with ties broken by minimum norm. The half-net bounds the Euclidean error by four times the directional tolerance. This proves the bound without knowing \(\sigma\).

The same trimming argument applied directly to the edited rows gives this order for full data whenever \(J=O(d)\). For the reverse bound take normal laws with covariance \(I_d\) and means separated by \(c_\ell\sqrt{d/n}\), making no edits. The minimum sum of testing errors is \(2\Phi(-c_\ell\sqrt d/2)\) by projection on the line of the means, with \(\Phi\) the standard normal distribution function. For sufficiently small \(c_\ell>0\) this exceeds \(2e^{-\ell d}\). Thus the full-data order is sharp.
\end{proof}

\begin{cor}\label{co:transition}
Let \(d=o(n)\) and \(\log(1/\delta)/d\to\ell\in(0,\infty)\). Use squared error divided by \(\sigma^2\). For independent observations as above and \(J\le c_*d\), reducing the absolute constant if necessary, the minimax squared radius at failure probability \(\delta\) has order \(d/n\) precisely for \(n+J<a_d\). At the first failing size \(n=\lceil a_d\rceil-J\) it has order \(n/d\).

For i.i.d.\ observations the same threshold holds for \(J\le c_\ell d\) with some \(c_\ell>0\). From that first size onwards the squared radius is at least a constant times \(d^{4/3}/n\), even if the unknown law is a finite Gaussian mixture with covariance \(I_d\).
\end{cor}
\begin{proof}\phantomsection\label{pf:transition}
Below the count use Theorem~\ref{th:stat} with exponent \(2\ell\). Above or at the count use the independent-observation comparison \cite[Theorem~10]{rates}, taking \(c_*<1/6\). For two or more replacements the squared radius is of order \(n/d\). For \(J=0,1\) put \(q=2-J,\ B_0=\delta^{-1/q}\) and \(x=n^2/(dB_0)\). The squared radius is of order
\[
 \frac{B_0}n\min\{x,x^{1/(q+1)},d^{1/q}\}.
\]
At the first size \(x\to0\), giving \(n/d\). Throughout the range each of the three terms divided by \(d/n\), including the prefactor, tends to infinity since \(n\gtrsim d^2\) and \(B_0\) grows exponentially.

For the i.i.d.\ assertion, the lower bound of \cite[Theorem~1(ii)]{first} gives an error exceeding \(c d^{4/3}/n\) with probability at least \(c'd^{-11/3}e^{-9J}\) for absolute \(c,c'>0\) whenever \(J=o(d)\) and \(n+J\ge a_d\). With these constants the inequality holds for all \(J\le c_0d\) for some \(c_0>0\) in sufficiently large dimension. Otherwise choose failures along increasing dimensions with \(J/d\to0\). The condition \(d=o(n)\) then follows from the count, contradicting that theorem. Take \(c_\ell\le\min(c_*,c_0,\ell/18)\) so the probability exceeds \(\delta\).
\end{proof}

Here is a finite comparison for identically distributed observations which explains the statistical significance of the row count. The joint laws in Theorem~\ref{th:edit}(ii) allow dependence between rows. Its conclusion alone gives no lower bound for estimating a population mean from independent observations.

Let \(M_s(\eta)\) be the infimum squared radius for a Borel estimate of the mean from \(s\) independent observations of one law with a density and covariance bounded by \(I_d\), uniformly at failure probability \(\eta\). Let \(V_{n,J}(\delta)\) denote the corresponding value using only \(S\) after up to \(J\) arbitrary edits. We also use the convention of no given scale, dividing squared error by the operator norm of the covariance in both definitions.
\begin{prop}\label{pr:thin}
Under Theorem~\ref{th:edit}(i), take integers \(l\ge2,\ 1\le s\le n-4(l-1)J\) and \(p_*=\binom{n-4(l-1)J}s/\binom ns\). Then in either convention
\[
 M_n(\delta)\le V_{n,J}(\delta)
 \le C_{d,l} M_s(\delta p_*/l),\qquad
 C_{d,l}=\max\left\{1,\frac{dl}{(d+1)(l-1)}\right\}.
\]
\end{prop}
\begin{proof}\phantomsection\label{pf:thin}
The left inequality follows by making no edits. Use any full-sample decision on \(s\) rows at failure probability \(\delta p_*/l\). At each observed summary consider all closed balls for which some compatible generic original list gives conditional probability less than \(p_*/l\) of the decision falling outside the ball, when fed \(s\) uniformly sampled distinct rows in random order. The ball on the true mean with the guaranteed radius (including the scale factor if needed) is retained except on an event of probability at most \(\delta\), by Markov's inequality on the original sample.

Any \(l\) retained balls intersect. Indeed order their witnessing lists with at least \(n-4(l-1)J\) common rows aligned by comparison with the first. Use the same random indices throughout. The inputs coincide with probability at least \(p_*\), while the union of failures has smaller probability.

We show that a common point exists after multiplying all radii
by \(\sqrt{C_{d,l}}\). For a finite family with positive radii,
minimize the maximum squared distance divided by squared radius,
with minimum \(R^2\). If \(R>1\), translate the minimizer to zero.
It belongs to the convex hull of the active centres, since otherwise
there is a strict descent direction. Use \(m\le d+1\) active balls
with positive weights \(p_i\) of sum one and \(\sum p_i c_i=0\).
Their own minimum is still \(R^2\) by averaging squared distances.
Necessarily \(m>l\).

Put \(M=\sum p_i\|c_i\|^2\), \(q_i=p_i\|c_i\|^2/M\).
On deleting ball \(i\), minimize the weighted sum of squared
distances over the remaining centres and divide by their weighted
sum of squared radii. Since \(\|c_j\|^2=R^2 r_j^2\), this lower
bounds their optimal squared dilation by
\[
 R^2\left(1-\frac{p_iq_i}{(1-p_i)(1-q_i)}\right).
\]
For some \(i\) the subtracted fraction is at most \(1/(m-1)^2\).
Otherwise every \(q_i\) exceeds
\((1-p_i)/(1-p_i+(m-1)^2p_i)\), whose sum is at least one
by convexity. Repeat on the smaller family, passing to an active
subfamily if needed. The successive factors are bounded below in
product by
\(\prod_{j=l+1}^{d+1}(1-1/(j-1)^2)=l^{-1}(l-1)(d+1)/d\)
when \(l\le d+1\). The last family intersects. For \(l>d+1\)
the initial active family already intersects. Approximate zero
radii from above and use compactness, fixing one ball in the
infinite case. This geometric factor is optimal for balls alone
by the circumradii of the faces of a regular simplex.

A Borel choice can be made as follows. Map decision space into the open unit ball by \(x\mapsto x/(1+\|x\|)\). For each fixed closed dyadic cube in the enclosing compact box, failure of the enlarged family to meet inside that cube has a finite witness by compactness. For given finitely many balls this failure is open in their parameters. Thus the failure sets are analytic, as the witnessing lists and edits are Borel conditions with auxiliary variables. At each subdivision the failures of the children have empty intersection on the Borel set assigned to their parent. By the separation theorem for analytic sets they have Borel supersets with empty intersection (separate each in turn from the intersection of the others). Choose the first child outside its enlarged failure set. The nested cubes yield a Borel choice, returning zero if the limit is on or outside the sphere, possible only for the empty family. Taking infima proves the bound.
\end{proof}

In particular suppose \(J=o(d),\ d=o(n)\) and \(\log(1/\delta)/d\to\lambda\in(0,\infty)\). Wherever the normalized clean value \(nM_n(\delta)/d\) has a continuous limit as a function of this ratio, the edited value has the same limit below the count. Indeed take \(s=\lfloor(1-\rho)n\rfloor\) for fixed \(0<\rho<1\), so \(p_*\ge(\rho/2)^{4(l-1)J}=\exp(-o(d))\). Then send \(\rho\) to zero and \(l\) to infinity.

\clearpage\section{The optimal fraction of the dimension}
Let \(c_{\rm aff}\) be the supremum of the constants for which Theorem~\ref{th:edit}(i) holds in every sufficiently large dimension. We have proved
\[
 0<c_{\rm aff}\le 1-1/\sqrt3 .
\]
What is \(c_{\rm aff}\)? At the upper endpoint, the construction of Theorem~\ref{th:scale} uses just one direction of displacement and a quadratic form of reduced rank. Proposition~\ref{pr:parallel} and Theorem~\ref{th:manydirections} match this constant whenever the displacements span a space of sublinear dimension. A general lower bound must control lists whose displacements can span the whole ambient space. The simultaneous Hessian estimates here require a substantial reserve of unused normal directions.
\phantomsection\addcontentsline{toc}{section}{References}
\par\medskip\noindent\textbf{Companion proofs.}
The source archive includes the cited arguments in \texttt{anc/proofs}.
The file names use the bibliography keys \texttt{first}, \texttt{rates}.

\medskip\noindent Eren Ercan\quad\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}
\end{document}